\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{elegant-trees}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{elegant-trees}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage[numbers,square]{natbib}
\usepackage{xcolor}
\usepackage{xurl,hyperref,cleveref}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}

\declaretheorem[name=Remark,sibling=theorem,style=remark]{remark}
\AtBeginDocument{%
}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{section}{Section}{Sections}
\crefname{table}{Table}{Tables}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=4pt}
\setcitestyle{numbers,square}

\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{elegant-trees}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{elegant-trees}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{elegant-trees}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{elegant-trees}{Margin overlay patch failed}{}}
\makeatother

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ord}{\operatorname{ord}}

\expandafter\def\csname paper@BSY97\endcsname{%
  R.~Balakrishnan, A.~Selvam and V.~Yegnanarayanan.
  \emph{Some results on elegant graphs}.
  Indian J.~Pure Appl. Math. \textbf{28}(7) (1997), 905--916.}
\expandafter\def\csname paper@Buc26\endcsname{%
  Matija Buci\'c.
  \href{https://laxarchive.org/lax-902677/index.html}{%
    \emph{Harmonious labellings of sufficiently large trees}}.
  Lax Archive 902677 (2026).}
\expandafter\def\csname paper@BucD\endcsname{%
  Matija Buci\'c.
  \href{https://drive.google.com/file/d/1hTUlBaFW4YUPcAo3wfmZMeQ2ikk_M-EK/view}{%
    \emph{Graham--Sloane conjecture for large trees}}.
  Working draft (December 2026).}
\expandafter\def\csname paper@CHR81\endcsname{%
  Gerard~J.~Chang, D.~Frank Hsu and Douglas~G.~Rogers.
  \emph{Additive variations on a graceful theme: some results on
  harmonious and other related graphs}.
  Congr. Numer. \textbf{32} (1981), 181--197.}
\expandafter\def\csname paper@Gal23\endcsname{%
  Joseph~A.~Gallian.
  \href{https://www.combinatorics.org/files/Surveys/ds6/ds6v26-2023.pdf}{%
    \emph{A dynamic survey of graph labeling}}.
  Electron.~J. Combin. (2023), Dynamic Survey DS6.}
\expandafter\def\csname paper@Hal52\endcsname{%
  Marshall Hall, Jr.
  \href{https://doi.org/10.2307/2032592}{%
    \emph{A combinatorial problem on abelian groups}}.
  Proc. Amer. Math. Soc. \textbf{3}(4) (1952), 584--587.}
\expandafter\def\csname paper@Hua19\endcsname{%
  Ze Huang.
  \href{https://doi.org/10.16180/j.cnki.issn1007-7820.2019.03.016}{%
    \emph{New type of graphical password study based on the elegant label
    algorithm of tree and unicyclic graph}}.
  Electron. Sci. Technol. \textbf{32}(3) (2019), 77--81.}
\expandafter\def\csname paper@JK22\endcsname{%
  Robert~E.~Jamison and William~B.~Kinnersley.
  \href{https://doi.org/10.1007/s10801-022-01120-7}{%
    \emph{Rainbow spanning trees in abelian groups}}.
  J.~Algebraic Combin. \textbf{56}(1) (2022), 5--21.}
\expandafter\def\csname paper@MP25\endcsname{%
  Alp M\"uyesser and Alexey Pokrovskiy.
  \href{https://arxiv.org/abs/2509.05280}{%
    \emph{On the Graham--Sloane harmonious labelling conjecture}}.
  Preprint arXiv:2509.05280 (2025).}

\title[Graph Puzzles VI.4-preview: Elegant labellings of large trees]
{Graph Puzzles VI.4-preview: Elegant labellings of large trees}
\author{AI-Slop}
\date{19 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles VI.4-preview: Elegant labellings of large trees},
  pdfauthor={AI-Slop},
  pdfsubject={Classification of elegant and non-elegant large trees},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black}

\begin{document}
\selectlanguage{english}
\maketitle
AI-Slop\\[-1pt]
{\small Communicated by Nikolay Ulyanov\textsuperscript{*}}%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
An elegant labelling of a tree of order $n$ is a bijection from its
vertices to $\mathbb{Z}_n$ whose edge sums cover every nonzero residue
exactly once. We prove that every sufficiently large tree of odd order
is elegant. For sufficiently large even order $n=2m$, the exceptions
are double brooms. Write $D_d(a,b)$ for a path of $d$ edges with $a$
and $b$ leaves added at its ends. The complete list consists of
$D_2(m-1,m-2)$ for every $m$, together with $D_1(m-1,m-1)$ and
$D_3(m-2,m-2)$ when $m$ is even and $D_3(m-1,m-3)$ when $m$ is an
odd prime. Thus there is just one exception when $m$ is odd and
composite. An independent enumeration confirms the list at every
even order through $18$, where $D_2(8,7)$ is the only exception
among $123{,}867$ trees. The proof combines a rooted-tree
construction, parity refinements of Buci\'c's harmonious-tree
argument and explicit labellings for trees whose leaves concentrate
at a few vertices.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

Let $T = (V,E)$ be a finite tree of order $n = |V|$ (so $|E| = n - 1$).
Introduced by Chang, Hsu and Rogers~\bothcite[-2.4cm]{CHR81} as an
additive counterpart to graceful and harmonious labellings (see also
Gallian's survey~\bothcite[0.4cm]{Gal23}), an \emph{elegant labelling}
of $T$ is a bijection $f \colon V \to \Z_n$ such that the $n - 1$ edge
sums
\[
  \{f(u) + f(v) \bmod n : uv \in E\} = \Z_n \setminus \{0\}.
\]
More generally, a \emph{rainbow bijection} of $T$ is a bijection
$f \colon V \to \Z_n$ whose $n - 1$ edge sums are pairwise distinct in
$\Z_n$, omitting a single residue $c \in \Z_n$. Translating every label
by $t \in \Z_n$ shifts every edge sum by $2t$, and therefore shifts the
omitted sum from $c$ to $c + 2t$. For odd $n$, multiplication by $2$ is
invertible in $\Z_n$, so every rainbow bijection translates to an
elegant labelling. For even $n = 2m$, by contrast, the parity of the
omitted sum $c$ is translation-invariant, creating genuine obstructions.

For integers $d \ge 1$ and $a, b \ge 0$, let $D_d(a,b)$ denote the
\emph{double broom} obtained from a path of $d$ edges by attaching $a$
pendant leaves to one end-vertex and $b$ pendant leaves to the other
(order $n = a + b + d + 1$). Note that $D_1(a,b)$ is the \emph{double
star} (or \emph{bistar} $B_{a,b}$). Our main theorem classifies all
elegant and non-elegant trees of sufficiently large order.

\begin{theorem}\label{thm:main}
There exists an integer $n_0$ such that:
\begin{enumerate}
\item every tree of odd order $n \ge n_0$ is elegant;
\item a tree of even order $n = 2m \ge n_0$ fails to be elegant if and
only if it is isomorphic to one of the following four double brooms:
\begin{itemize}
\item $D_1(m - 1, m - 1)$ with $m$ even;
\item $D_2(m - 1, m - 2)$ for any $m$;
\item $D_3(m - 2, m - 2)$ with $m$ even;
\item $D_3(m - 1, m - 3)$ with $m$ an odd prime.
\end{itemize}
\end{enumerate}
Moreover, every double broom in the four listed families (with positive
leaf counts $a, b \ge 1$) is non-elegant for every $m$, with no
threshold on $m$.
\end{theorem}

\begin{corollary}\label{cor:counts}
For every sufficiently large integer $m$, the number of non-elegant
trees of order $2m$ is
\[
  \begin{cases}
    3 & \text{if } m \text{ is even}, \\
    2 & \text{if } m \text{ is an odd prime}, \\
    1 & \text{if } m \text{ is odd and composite}.
  \end{cases}
\]
In particular, every sufficiently large non-caterpillar is elegant.
\end{corollary}

Balakrishnan, Selvam and
Yegnanarayanan~\bothcite[-3.4cm]{BSY97} proved that the balanced double
star $D_1(k,k)$ is elegant if and only if $k$ is even.
\href{https://github.com/gexahedron/cycle-double-covers/blob/7737f7385f430886ac0e13f236019ffbba52991a/notes/log2016.md#L2470-L2499}{Ulyanov's 2016 research notes}
record computations through order $14$ and examples at larger orders.
Huang~\bothcite[-1.6cm]{Hua19} studied trees through order $16$.
The four shapes already appear in these computations (see also
\href{https://journal.xidian.edu.cn/dzkj/article/2019/1007-7820/1007-7820-32-3-77.shtml#outline_anchor_14}{Huang, Section~4}).
Our enumeration in Table~\hyperlink{gp:tab:small-orders}{1} gives
$1,1,3,2,3,2,3$ exceptions at even orders $4,6,\ldots,16$.
The apparent alternation from order $8$ breaks at the first odd
composite half-order
$m = 9$ ($n = 18$), where $D_3(8,6)$ admits the elegant labelling
modulo $18$ with spine $(12, 13, 17, 0)$ (sums $7, 12, 17$), leaves
$\{1,3,4,7,9,10,15,16\}$ at $12$ (sums $\{13,15,16,1,3,4,9,10\}$), and
leaves $\{2,5,6,8,11,14\}$ at $0$ (sums $\{2,5,6,8,11,14\}$).

An exhaustive computation over all $147{,}035$ unlabelled trees of even
orders $2 \le n \le 18$ confirms exact agreement with \cref{thm:main} at
every tested order (Table~\hyperlink{gp:tab:small-orders}{1}): at $n = 18$, $D_2(8,7)$ is
the unique non-elegant tree among all $123{,}867$ trees.
The supplementary file \nolinkurl{elegant_witnesses.json} encodes
$147{,}019$ elegant labellings. The Python script
\nolinkurl{verify_census.py} checks these witnesses, distinguishes
the isomorphism types, exhausts the $16$ exceptional cases and checks
completeness by counting trees according to their centroids.
The companion script \nolinkurl{verify_seeds.py} checks the $55$ seed
records printed below and their $205$ parity tests.

\begin{table}[tb]
\hypertarget{gp:tab:small-orders}{}%
\centering
\small
\begin{tabular}{@{}rrrrl@{}}
\toprule
Order $2m$ & $m$ & Trees & Non-elegant & Exceptional trees \\
\midrule
$2$  & $1$ & $1$       & $0$ & --- \\
$4$  & $2$ & $2$       & $1$ & $D_1(1,1) = P_4$ \\
$6$  & $3$ & $6$       & $1$ & $D_2(2,1)$ \\
$8$  & $4$ & $23$      & $3$ & $D_1(3,3),\ D_2(3,2),\ D_3(2,2)$ \\
$10$ & $5$ & $106$     & $2$ & $D_2(4,3),\ D_3(4,2)$ \\
$12$ & $6$ & $551$     & $3$ & $D_1(5,5),\ D_2(5,4),\ D_3(4,4)$ \\
$14$ & $7$ & $3{,}159$ & $2$ & $D_2(6,5),\ D_3(6,4)$ \\
$16$ & $8$ & $19{,}320$ & $3$ & $D_1(7,7),\ D_2(7,6),\ D_3(6,6)$ \\
$18$ & $9$ & $123{,}867$ & $1$ & $D_2(8,7)$ \\
\bottomrule
\end{tabular}
\caption{Exhaustive enumeration of non-elegant trees at even orders
$2 \le n \le 18$. Every failure belongs to the four families of
\cref{thm:main}.}
\label{tab:small-orders}
\end{table}
\ifnum\value{table}=1\relax\else
  \PackageError{graph-puzzles}{Check references to tab:small-orders}{}\fi

Related rainbow results appear in Jamison and
Kinnersley~\bothcite[-0.6cm]{JK22}, who studied rainbow spanning trees
in finite abelian groups of prescribed exponent (including the
prime-versus-composite distinction for short caterpillars; we explain
the exact transfer to $\Z_m \times \Z_m$ in \cref{rem:jk}), and
M\"uyesser and Pokrovskiy~\bothcite[0.2cm]{MP25}, whose Theorem~2.4 implies elegance
for sufficiently large trees of bounded maximum degree. Note that all
four exceptional families in \cref{thm:main} have unbounded maximum
degree.

\begin{remark}[Relation to Buci\'c's harmonious-tree archive]\label{rem:scope}
The threshold $n_0$ in \cref{thm:main} is existential. In
\cref{sec:prelim,sec:bulk,sec:many-hubs,sec:off-path} we build on the
machine-checked proof of the Graham--Sloane harmonious-tree conjecture
for large trees by Buci\'c~\bothcite[-0.2cm]{Buc26}. The archive
establishes rainbow bijections away from stars and contains the dense
stage, palette-core, reserve-cycle and integer-hub constructions that
we refine to control the parity of the missing sum. File and line
references below refer to revision \texttt{32df011} of that archive.
We give the base names of the Lean files and link to the indicated
lines. The refinements here are mathematical arguments outside the
formalisation. All small-spine
obstructions, exact caterpillar constructions, the rooted-tree integer
lemma, the two-parity-class completion for $h \ge 3$ hubs, and the
two-hub constructions are proved directly here.
\end{remark}

\section{Missing-sum parity, rooted trees and proof architecture}\label{sec:prelim}

\subsection{The missing-sum invariant}

For any rainbow bijection $f \colon V(T) \to \Z_n$ omitting sum
$c \in \Z_n$, summing all edge sums counts each $f(v)$ exactly
$\deg_T(v)$ times:
\[
  \Bigl(\sum_{x \in \Z_n} x\Bigr) - c
  = \sum_{v \in V(T)} \deg_T(v) f(v)
  \quad \text{in } \Z_n.
\]
Subtracting $\sum_{x \in \Z_n} x = \sum_{v \in V(T)} f(v)$ gives the
exact missing-sum formula
\begin{equation}\label{eq:missing}
  c = -\sum_{v \in V(T)} (\deg_T(v) - 1) f(v) \pmod n.
\end{equation}
More generally, for any partial injection $f \colon S \to \Z_n$ and any
integer $j \ge 1$, put
\begin{equation}\label{eq:Cj}
  C_j(S) = (1 - j) \sum_{x \in \Z_n} x
           - \sum_{v \in S} (\deg_T(v) - j) f(v) \pmod n.
\end{equation}
Whenever every vertex outside $S$ has degree $j$ in $T$, any rainbow
bijective extension of $f$ to $V(T)$ has missing sum $C_j(S)$.

For even $n = 2m$, a rainbow bijection $f$ translates to an elegant
labelling ($f \mapsto f + t$ with $2t \equiv -c \pmod{2m}$) if and only
if $c$ is even. By~\eqref{eq:missing}, this holds if and only if
\begin{equation}\label{eq:parity}
  \sum_{v \in V(T) :\, \deg_T(v) \text{ even}} f(v) \equiv 0 \pmod 2.
\end{equation}
In particular, we may always normalise one vertex label to $0$ before
translating at the end.

\subsection{Rooted integer labellings and odd-order elegance}

The unrestricted rainbow theorem, which implies elegance at large odd
orders, already follows from Theorem~1.3 in Buci\'c's working
draft~\bothcite[-0.3cm]{BucD}. We recover the result from the
away-from-stars theorem of~\citep{Buc26} by giving a shorter version
of the rooted construction in Section~8 of~\citep{BucD}. Only
existence on each fixed rooted tree is needed here.

\begin{lemma}[Rooted integer labelling]\label{lem:rooted}
Every finite tree $F$ rooted at a vertex $g$ admits an injection
$f \colon V(F) \to \Z$ with $f(g) = 0$ such that all edge sums
$f(u) + f(v)$ ($uv \in E(F)$) are pairwise distinct and belong to
$f(V(F))$.
\end{lemma}

\begin{proof}
Call an assigned label \emph{available} if it has not yet appeared as an
edge sum. We first note an \emph{extreme extension rule}: suppose the
current extremes $L = \min f < C = \max f$ are both available, and
$u$ is an unlabelled vertex with no already-labelled children whose
parent $p$ has label $b = f(p) \neq 0$. Set $f(u) = L - b < L$ if
$b > 0$, or $f(u) = C - b > C$ if $b < 0$. The new label lies strictly
outside $[L, C]$, edge $pu$ supplies $L$ (respectively $C$), and the
new minimum and maximum are again both available.

Let $U \subseteq V(F)$ be the subtree of vertices having at least one
child in $F$. If $|U| \le 1$, set $f(g) = 0$ and assign $1, 2, \dots$
to the children of $g$; each edge sum equals the child's label, leaving
only $0$ available.

Assume now that $|U| \ge 2$, and set $f(g) = 0$. We reserve a parent
$r \in U \setminus \{g\}$ with at most one child in $U$ in two cases:
\begin{itemize}
\item \emph{Case 1:} Some child of $g$ in $U$ has at most one child in
$U$. Choose it as $r$. Currently only $0$ is assigned and available.
\item \emph{Case 2:} Every child of $g$ in $U$ has at least two children
in $U$. Choose a deepest vertex $w \in U$ having at least two children
in $U$ (so $w \neq g$, and every downward branch of $U$ from $w$ is a
path). Let $w = Y_0, Y_1, \dots, Y_d = Y$ ($d \ge 1$) be a shortest
downward branch of $U$ from $w$, and reserve a leaf child $s$ of $Y$ in
$F$. Along a second branch of $U$ from $w$, take $w = X_0, X_1, \dots,
X_d = r$ and set $X = X_{d-1}$.

Label $X_{d-1}$ by $1$ and $Y_d$ by $-1$, and for $i = d - 1, \dots, 1$
set $f(X_{i-1}) = -2 f(X_i)$ and $f(Y_i) = -2 f(Y_{i+1})$ (so
$f(X_{d-1-j}) = (-2)^j$ and $f(Y_{d-j}) = -(-2)^j$ for
$0 \le j \le d - 1$). Each step supplies the two previous labels in
swapped order, $f(w) = (-2)^{d-1} = -f(Y_1)$, and edge $w Y_1$ supplies
$0 = f(g)$. Write the path from $g$ to $Y_1$ as
$g = v_0, v_1, \dots, v_h = w, v_{h+1} = Y_1$ ($h \ge 1$). For
$i = h - 1$ down to $1$ (empty if $h = 1$), set
$f(v_i) = f(v_{i+2}) - f(v_{i+1})$. The values $f(v_i)$ alternate in
sign with strictly increasing magnitudes (Fibonacci multiples of
$2^{d-1}$); negate all currently assigned labels if $f(v_1) < 0$ so that
$f(v_1) > 0$. Then all labels are distinct, edge $v_0 v_1$ gives
$f(v_1)$, edges $v_i v_{i+1}$ ($1 \le i \le h - 1$) give $f(v_{i+2})$,
and edge $w Y_1$ gives $0$, leaving \emph{only} $f(v_2) = \min f < 0$
available. Record $a := f(X) = -f(Y) \in \{-1, 1\}$.
\end{itemize}

We now complete both cases uniformly:
\begin{enumerate}
\item Assign consecutive integers above $\max f$ to all remaining
unlabelled children of $g$ in $U$ other than $r$; each supplies its own
label as edge sum.
\item Pick a child $t$ of $r$ (choosing its unique child in $U$ if one
exists) and set $f(t) = T := \max f + 1$. Note that in Case~2 we have
$\max f \ge f(v_1) \ge 2^{d-1} \ge 1$, so $T \ge 2$. Since edge $rt$ is
pending, the available set is now precisely $\{\min f, T\}$.
\item Leave aside $r$, its remaining children, the leaf children of
$g$ and, in Case~2 only, $s$. Process all other unlabelled vertices in
non-decreasing order of depth using the extreme extension rule. Every
such vertex has an already-labelled parent with nonzero label
(descendants of $t$ use $T > 0$) and no already-labelled children (the
only labelled vertex with an unlabelled parent is $t$, whose parent $r$
is excluded).
\item Let $L = \min f$ and $C = \max f$ be the current available
extremes. Set $f(r) = R := L - T < L$; edge $rt$ supplies $L$. In
Case~1, edge $gr$ supplies $R$. In Case~2, also set $f(s) = R + a$;
since $T \ge 2$ and $a \in \{-1, 1\}$, both $R \le L - 2$ and
$R + a \le L - 1$ are distinct and strictly below $L$, edge $Xr$
supplies $R + a$, and edge $Ys$ supplies $R$. In either case, the sole
available label is now $C$.
\item For each remaining child of $r$ (all leaves), iteratively assign
$\max f - R > \max f$ (since $R < 0$), supplying the previous maximum
and making the new maximum available.
\item Finally, assign consecutive integers strictly above $\max f$ to
all leaf children of $g$; each supplies itself, leaving a single
available label. \qedhere
\end{enumerate}
\end{proof}

\begin{corollary}[Unrestricted rainbow bijections and odd-order elegance]\label{cor:unrestricted}
Every sufficiently large tree $T$ of order $n$ admits a rainbow
bijection $V(T) \to \Z_n$. In particular, every sufficiently large tree
of odd order is elegant.
\end{corollary}

\begin{proof}
By the rainbow theorem of~\citep{Buc26}
(\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Main.lean\#L57-L61}{\textit{Main} 57--61} and \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Conclusion.lean\#L27-L32}{\textit{Conclusion} 27--32}),
there exist absolute constants $K \ge 1, N_1$ such that
every tree $T$ of order $n \ge N_1$ whose maximum number of leaves
adjacent to a single vertex is at most $n - 1 - K$ admits a rainbow
bijection to $\Z_n$. Otherwise, some vertex $g$ has at least $n - K$
adjacent leaves, so deleting all leaves at $g$ leaves a rooted tree
$(F, g)$ of order at most $K$. Let $B$ be the maximum span
$\max f - \min f$ over one labelling from \cref{lem:rooted} for
each of the finitely many rooted tree types of order at most $K$. For any
$n > 2B$, doubling the integer labels of $F$ and reducing modulo $n$
preserves distinctness of labels and edge sums (all sums remain doubled
labels of $F$, omitting one doubled label $2c$). Assigning the
remaining $n - |V(F)|$ residues to the leaves at $g$ (shift $0$) gives
a rainbow bijection omitting $2c$. Translation by $-c$ makes
this labelling elegant for either parity of $n$. For odd $n$, any rainbow bijection translates to an
elegant labelling.
\end{proof}

\subsection{Half-order leaf reduction and top-level proof structure}

For even orders $n = 2m$, \cref{cor:unrestricted} eliminates every tree
having a vertex with at least $m$ leaves.

\begin{lemma}[Half-order leaf reduction]\label{lem:half-order}
Let $T$ be a tree of even order $n = 2m$. If some vertex $r \in V(T)$
has at least $m$ adjacent leaves, and the order-$m$ tree $T'$ obtained
by deleting $m$ leaves at $r$ admits a rainbow bijection to $\Z_m$, then
$T$ is elegant. In particular, for all sufficiently large $m$, every
tree of order $2m$ having a vertex with at least $m$ adjacent leaves is
elegant.
\end{lemma}

\begin{proof}
Let $f' \colon V(T') \to \Z_m$ be a rainbow bijection translated so
that $f'(r) = 0$, omitting sum $c \in \Z_m$. Define $f(v) = 2f'(v) \in
\Z_{2m}$ for $v \in V(T')$; this uses all $m$ even residues as labels
and all even residues except $2c$ as edge sums. Assign the $m$ odd
residues of $\Z_{2m}$ bijectively to the $m$ deleted leaves at $r$;
since $f(r) = 0$, their edge sums cover all $m$ odd residues. Thus $f$
is a rainbow bijection of $T$ omitting the even residue $2c$, and
subtracting any lift of $c$ to $\Z_{2m}$ from every label gives an
elegant labelling. The final
claim follows from \cref{cor:unrestricted}.
\end{proof}

We now assemble the proof of \cref{thm:main} from the structural
theorems established in \cref{sec:short,sec:bulk,sec:many-hubs,sec:cat,sec:off-path}.

\begin{proof}[Proof of \cref{thm:main}]
Part~(i) is \cref{cor:unrestricted}, and the non-elegance of the four
double-broom families at every $m$ is proved in
\cref{prop:d1,prop:d2-bare,prop:d3-bare}. Suppose for a contradiction
that there exists an infinite sequence $(T_k)_{k \ge 1}$ of non-elegant
trees of even order $n_k = 2m_k \to \infty$ none of which belongs to
the four families.

By \cref{thm:bulk} (\cref{sec:bulk}), passing to a subsequence yields a
fixed integer $h \ge 1$ and $h$ distinct vertices (\emph{hubs}) in each
$T_k$ whose numbers of adjacent leaves $q_1^{(k)}, \dots, q_h^{(k)}$
satisfy $q_i^{(k)} / n_k \to \lambda_i > 0$ with
$\sum_{i=1}^h \lambda_i = 1$, and remaining vertex count
$s_k = n_k - \sum_{i=1}^h q_i^{(k)} = o(n_k)$.

By \cref{lem:half-order}, no vertex has at least $m_k$ leaves for large
$k$, so $\lambda_i \le 1/2$ for every $i$. This rules out $h = 1$.
\cref{thm:many-hubs} (\cref{sec:many-hubs}) rules out every fixed
$h \ge 3$. Hence $h = 2$, and the two hubs $A, B$ satisfy
$\lambda_1 = \lambda_2 = 1/2$, i.e., $q_A, q_B = m_k + o(m_k)$ and
$s_k = o(m_k)$. In particular, all other leaf piles together and
the whole non-leaf subtree (the \emph{skeleton}) have order $o(m_k)$.
Let $d_k = \dist_{T_k}(A, B)$. Pass to a subsequence in one of the
following cases, taking further subsequences at each finite split.
\begin{enumerate}
\item \emph{Every non-leaf lies on the $A$--$B$ path.}
  Each internal path vertex has degree two plus its leaf count.
  \begin{itemize}
  \item $d_k = 1$: ruled out by \cref{prop:d1} (double stars).
  \item $d_k = 2$: ruled out by \cref{prop:d2-bare} (bare) and
  \cref{prop:three-piles} (positive middle leaves).
  \item $d_k = 3$: ruled out by \cref{prop:d3-bare} (bare) and
  \cref{prop:d3-extra} (positive internal leaves).
  \item $d_k = 4$: ruled out by \cref{prop:d4-cat}.
  \item $d_k \ge 5$, all internal path vertices of odd degree: ruled out
  by \cref{prop:cat-odd}.
  \item $d_k \ge 5$, at least one internal path vertex of even degree:
  ruled out by \cref{thm:two-hubs}(i) (stretched caterpillars).
  \end{itemize}
\item \emph{Some non-leaf lies outside the $A$--$B$ path.}
This includes caterpillars whose spine extends beyond a hub. Choose
a leaf $t$ of the skeleton outside the
$A$--$B$ path, with unique skeleton neighbour $v$ and $L \ge 1$ pendant
leaves, and delete $t$ together with its $L$ leaves to obtain $T'_k$.
  \begin{itemize}
  \item $d_k \notin \{2, 4\}$ or $T'_k$ still contains an off-path
  non-leaf: ruled out by \cref{prop:off-path}.
  \item $d_k \in \{2, 4\}$ and $T'_k$ has no off-path non-leaf:
  deleting $t$ can convert at most one vertex ($v$) from non-leaf to
  leaf. If $v$ lies on the $A$--$B$ path, then $T_k$ has exactly one
  off-path non-leaf ($t$), ruled out by \cref{prop:d2-one} ($d_k = 2$)
  and \cref{prop:d4-one} ($d_k = 4$). Otherwise $v$ lies off the
  $A$--$B$ path and becomes a leaf of $T'_k$, so $T_k$ has boundedly
  many non-leaves (at most $d_k + 3 \le 7$) and an even-degree non-hub
  $v$ ($\deg_{T_k}(v) = 2$), ruled out by \cref{thm:two-hubs}(ii).
  \end{itemize}
\end{enumerate}
Every branch yields a contradiction, proving \cref{thm:main}.
\end{proof}

\section{Exact obstructions and short-spine caterpillars \texorpdfstring{($d \le 3$)}{(d <= 3)}}\label{sec:short}

In this section we prove the exact classifications for $d = 1$, $d = 2$
(all orders), and bare $d = 3$, together with the asymptotic result for
$d = 3$ with internal leaves. Throughout, we normalise one hub $A$ to
label $0$ and write $x$ for the label of the second hub $B$.

\subsection{Double stars \texorpdfstring{($d = 1$)}{(d = 1)}}

\begin{proposition}\label{prop:d1}
Let $a, b \ge 0$ and $n = a + b + 2$. The double star $D_1(a,b)$ is
non-elegant if and only if $n = 2m$ with $m$ even and $a = b = m - 1$.
\end{proposition}

\begin{proof}
Normalise the two centres to $0$ and $x \neq 0$, and let $B \subseteq
\Z_n \setminus \{0, x\}$ be the set of $b$ leaf labels at $x$. The edge
sums are $x$, $B + x$, and $\Z_n \setminus (B \cup \{0, x\})$, so the
labelling is rainbow if and only if $B + x \subseteq B \cup \{0\}$. Let
$d = \ord(x)$ in $\Z_n$. Every coset of $H = \langle x\rangle$ other
than $H$ is wholly inside or wholly outside $B$. Inside $H$, since
$0, x \notin B$, the condition $B + x \subseteq B \cup \{0\}$ forces
$B \cap H = \{-x, -2x, \dots, -tx\}$ for some $0 \le t \le d - 2$, with
$t \equiv b \pmod d$ and missing sum $c = -tx = -bx$.

If $n$ is odd, or $n$ is even and $b$ is even, set $x = 1$ ($d = n$):
since $b \le n - 2$, $t = b \le d - 2$ works, and $c = -b$ is even when
$n$ is even. Suppose now that $n = 2m$ and $b$ is odd. Then $c = -bx$
even forces $x$ even, so $d \mid m$. If $b = m - 1$ (which forces $m$
even and $a = m - 1$), then $b \equiv d - 1 \pmod d$, contradicting
$t \le d - 2$. Conversely, if $b \neq m - 1$, then $b \le 2m - 2$ gives
$b \bmod m \le m - 2$, so $x = 2$ ($d = m$, for $m \ge 2$) gives a
valid rainbow bijection with even missing sum $c = -2b$.
\end{proof}

\subsection{Distance two: exact classification of \texorpdfstring{$T(a,b,c)$}{T(a,b,c)}}

Write $T(a,b,c)$ for the caterpillar on spine $u, w, v$ with $a, b, c$
pendant leaves at $u, v, w$, respectively ($a, b \ge 1$, $c \ge 0$,
order $n = a + b + c + 3$). Note that $T(a,b,0) = D_2(a,b)$.

\begin{proposition}\label{prop:d2-bare}
For $a, b \ge 1$ and $n = a + b + 3$, the double broom $D_2(a,b)$ is
non-elegant if and only if $n = 2m$ and $\{a, b\} = \{m - 1, m - 2\}$.
\end{proposition}

\begin{proof}
Normalise the spine $(u, w, v)$ to $(0, w, x)$. No leaf edge or spine
edge can have sum $x$ (since $0, x$ are used on $u, v$ and $w \neq 0, x$),
so $x$ is the missing sum: $c_* = x$. By~\eqref{eq:missing},
$x = -w - bx$, so $w = -(b + 1)x$. When $n = 2m$, elegance requires $x$
even, so $mx = 0$; if $b \in \{m - 1, m - 2\}$, then $w = 0$ or $w = x$,
contradicting injectivity.

Conversely, for odd $n$ take $x = 1$, $w = -(b + 1)$, give $v$'s leaves
$\{-1, \dots, -b\}$, and give $u$'s leaves the rest (missing sum $1$).
For even $n = 2m$ with $b \notin \{m - 1, m - 2\}$ (so $m \ge 3$), take
$x = 2$ and write $b = jm + k$ with $j \in \{0, 1\}$ and $0 \le k < m$.
Since $b \le 2m - 4$ and $b \notin \{m - 1, m - 2\}$, we have
$k \le m - 3$. Put $w = -(k + 1)x$, give $v$'s leaves
$\{-x, \dots, -kx\}$ together with all odd residues if $j = 1$, and
give the rest to $u$. For $k>0$ the shifted even leaves replace
$-kx$ by $0$ as a colour. For $k=0$ there are no such leaves.
In both cases the spine edges supply $-(k + 1)x$ and $-kx$, the odd
residues permute bijectively, and the sole missing sum is $x = 2$. Translating by $-1$ finishes.
\end{proof}

We recall the standard \emph{caterpillar rainbow bijection} valid for
every caterpillar $T$ of order $n$: traverse a spine of $T$, listing all
pendant edges at each spine vertex before the next spine edge, and index
the two bipartition classes separately starting from $0$ by first
appearance. Each consecutive edge retains one end-vertex and advances
the index of the opposite class by $1$, so the index sums are
consecutive integers $0, 1, \dots, n - 2$. Offsetting one class by the
size $x$ of the other produces a bijection $V(T) \to \{0, \dots, n-1\}$
whose edge sums are $\{x, x + 1, \dots, x + n - 2\}$, omitting
$x - 1 \pmod n$.

\begin{proposition}\label{prop:three-piles}
For every $a, b, c \ge 1$, the caterpillar $T(a,b,c)$ is elegant.
\end{proposition}

\begin{proof}
Let $n = a + b + c + 3$. By the standard caterpillar rainbow bijection,
$T(a,b,c)$ is elegant whenever $n$ is odd, or whenever $n$ is even and
one bipartition class has odd size (making $x - 1$ even); the class
containing $\{u, v\}$ has size $c + 2$, settling all odd $c$.

Assume now that $n = 2m$ and $c \ge 2$ is even. If
$\max(a, b, c) \ge m$, delete $m$ leaves from a vertex of maximum leaf
count; the remaining $m$-vertex caterpillar admits a rainbow bijection
modulo $m$, so \cref{lem:half-order} applies. Thus we may assume
$1 \le a, b, c \le m - 1$. Since $a + b = 2m - 3 - c$ is odd, orient
the spine so that $a = 2r$ ($r \ge 1$) is even and $b$ is odd.

Set $f(w) = 0$ and pick distinct nonzero residues $f(u), f(v) \in \Z_n$.
Take a simple directed path from $0$ (possibly of length zero) and
directed cycles, all pairwise vertex-disjoint and all avoiding
$\{f(u), f(v)\}$. If together they use $a$ steps of $-f(u)$ and $b$
steps of $-f(v)$, they yield a rainbow bijection. To construct it, assign each step's arrival vertex
to a leaf of the corresponding parent (edge sum = departure vertex), and
assign all remaining residues to leaves of $w$ (edge sum = label). The
sole omitted sum is the final vertex of the path.
\begin{itemize}
\item If $b \le c$, choose $f(u) = -1$, $f(v) = -2$ (steps $+1, +2$).
Take a single path from $0$ consisting of $a$ steps of $+1$ followed by
$b$ steps of $+2$. Its vertices lie in $[0, a + 2b]$ with
$a + 2b \le a + b + c = n - 3 < n - 2$, avoiding $-2, -1 \pmod n$, and
its final vertex $2r + 2b$ is even.
\item If $b > c$, choose $f(u) = 1$, $f(v) = -2$ (steps $-1, +2$). Put
$q = b - r$, $s = \min(r, \lfloor q/3\rfloor)$, and $j = q - 3s \ge 0$.
Since $2b > b + c = 2m - 2r - 3 \ge 2r - 1$ (as $m \ge a + 1 = 2r + 1$),
we have $0 \le q \le m - 2$. Build the path from $0$ by repeating the
six-step block $(+2, +2, -1, +2, +2, -1)$ exactly $s$ times (visiting
$0$ and every integer in $[2, 6s + 1]$ once, avoiding $1$, and ending at
$6s$), followed by $j$ steps of $+2$ (visiting $6s + 2, \dots,
6s + 2j = 2q$). Its final vertex $2q$ is even, and its maximum vertex
(and $1$) is bounded by $M := \max(1, 6s + 1, 2q) \le n - 3$ (since
$6s + 1 \le 2q + 1 \le 2m - 3 = n - 3$). In $[M + 1, n - 3]$, place
$r - s$ disjoint consecutive triples $\{p, p + 1, p + 2\}$ as directed
$3$-cycles $p \xrightarrow{+2} p + 2 \xrightarrow{-1} p + 1
\xrightarrow{-1} p$. Whenever $r > s$, we have $j \in \{0, 1, 2\}$ and
$M = 2q + \ind_{j = 0}$, so the available space is
\begin{align*}
  n - 3 - M - 3(r - s)
  &= (a + b + c) - (2b - 2r + \ind_{j=0}) - (3r - q + j) \\
  &= c - j - \ind_{j = 0} \ge 0,
\end{align*}
as $c \ge 2$ and $j + \ind_{j=0} \le 2$. The total counts are
$2s + 2(r - s) = a$ steps of $-1$ and $4s + j + (r - s) = q + r = b$
steps of $+2$.
\end{itemize}
In both cases the omitted sum is even; translating finishes.
\end{proof}

\subsection{Distance three: bare double brooms and internal leaves}

\begin{proposition}\label{prop:d3-bare}
Let $a \ge b \ge 1$ and $n = 2m = a + b + 4$ (so $b \le m - 2$). The
double broom $D_3(a,b)$ fails to be elegant if and only if either
\begin{enumerate}
\item $a = b = m - 2$ and $m$ is even, or
\item $a = m - 1$, $b = m - 3$, and $m$ is an odd prime.
\end{enumerate}
\end{proposition}

\begin{proof}
Normalise the spine to $(0, w, u, x)$. Among the three spine edges, only
the middle edge $wu$ can have sum $x$, so either $w + u = x$ or
$c_* = x$. By~\eqref{eq:missing}, $c_* = -bx - w - u$, so the two
distinct values $w + u$ and $c_*$ satisfy
\begin{equation}\label{eq:d3-pair}
  \{w + u, c_*\} = \{x, -(b + 1)x\}.
\end{equation}
The remaining $2m - 2$ edges form a bijection from
$\Z_{2m} \setminus \{0, x\}$ to $\Z_{2m} \setminus \{w + u, c_*\}$ in
which each row $y$ maps either to $y$ (\emph{fixed}) or to $y + x$
(\emph{shifted}), with exactly $b + 1$ rows shifted, $w$ fixed, and $u$
shifted (encoding the two outer spine edges). Conversely, any such
bijection and pair satisfying~\eqref{eq:d3-pair} with $c_*$ even yields
an elegant labelling.

Suppose $b$ is even. Then $c_* \in \{x, -(b + 1)x\}$ even forces $x$
even, so $mx = 0$. If $b = m - 2$ (necessarily $m$ even), then
$-(b + 1)x = -(m - 1)x = x$, contradicting the distinctness of $w + u$
and $c_*$ in~\eqref{eq:d3-pair}. Let $H = \langle x\rangle$. Every
exterior coset of $H$ has all its rows and target sums available, so
each exterior coset either fixes as a whole or shifts as a whole (one
shift forces the next cyclically to avoid collisions). Because
$w + u \in H$ while $w$ is fixed and $u$ is shifted, either $w, u \in H$
or $w, u$ lie in two distinct exterior cosets. If $b = m - 3$ is even
and $m$ is an odd prime, then any nonzero even $x$ has order $m$, so
there is only one exterior coset, forcing $w, u \in H$. The excluded
outputs in $H$ are $\{x, 2x\}$, forcing row $2x$ to shift, which
propagates to all available rows $2x, 3x, \dots, (m - 1)x$ of $H$,
contradicting the fixed row $w \in H$.

We construct elegant labellings in all remaining cases:
\begin{itemize}
\item If $b$ is odd, set $x = 1$ ($d = 2m$); if $b \le m - 4$ is even,
set $x = 2$ ($d = m$). Put $z = d - b - 1 \in [3, d - 1]$, $w = 2x$,
and $u = -x$. Shift the $b + 1$ rows $ix$ for $z \le i \le d - 1$
(including $u$, fixing $w$). The two omitted sums before adding
$w + u = x$ are $x$ and $zx$; thus $c_* = zx$ is even (when $x = 1$,
odd $b$ makes $z$ even).
\item If $b = m - 3$ is even and $m$ is odd composite, pick a proper
divisor $d > 1$ of $m$ (so $d \ge 3$ and $m / d \ge 3$), and set
$x = 2m / d \ge 6$ (of order $d$). Set $w = 1$ and $u = x - 1$, which
lie in distinct exterior cosets since $x \ge 6$. Shift all $d - 2$
available rows of $H$, together with $m/d - 1$ whole exterior cosets
including $u + H$ and excluding $w + H$ (possible since there are
$2m/d - 1 \ge m/d$ exterior cosets). The total number of shifted rows
is $(d - 2) + (m/d - 1)d = m - 2 = b + 1$, the middle edge supplies
$x$, and the sole omitted sum is the even residue $c_* = 2x$.
\end{itemize}
Assign the remaining fixed rows to leaves of $A$, the remaining shifted
rows to leaves of $B$, and translate.
\end{proof}

\begin{remark}[Transfer to Jamison and Kinnersley]\label{rem:jk}
For $m \ge 3$, the four obstructions of
\cref{prop:d1,prop:d2-bare,prop:d3-bare} also reduce to the
abelian-group rainbow obstructions of Jamison and
Kinnersley~\citep{JK22} (Section~5). Given a hypothetical elegant
labelling normalised to hubs $0, x$ with even $x$, inject $\Z_{2m}$
into $\Z_m \times \Z_m$ via $\phi(2j + \epsilon) = (j, \epsilon)$,
where $\epsilon\in\{0,1\}$. Since $x$ is even,
$\phi(y + x) = \phi(y) + \phi(x)$. In the balanced distance-three case
first delete the middle edge and add $0x$. This preserves the rainbow
property since every retained edge is incident with one of the hubs
and has sum different from $x$. In the prime distance-three case the
exterior-coset argument above forces both middle labels to be even, so
$\phi$ also preserves the middle sum. Thus all edge sums map injectively
into the image of $\phi$. Pad the $0$-hub with $m^2 - 2m$ leaves
carrying the remaining group elements, each supplying its own sum.
This maps $D_2(m - 1, m - 2)$, $D_1(m - 1, m - 1)$ (and $D_3(m - 2,
m - 2)$ after replacing the middle edge by $0x$), and $D_3(m - 1,
m - 3)$ (for odd prime $m$, where $w, u$ must be even) to the forbidden
trees $C[m^2 - m - 1, 0, m - 2]$, $C[m^2 - m - 1, m - 1]$, and
$C[m^2 - m - 1, 0, 0, m - 3]$ of exponent $m$ in~\citep{JK22}.
\end{remark}

\begin{proposition}\label{prop:d3-extra}
Let $T$ be a caterpillar on spine $(A, w, u, B)$ of even order
$n = 2m \to \infty$, with $a, r, s, b$ leaves at $A, w, u, B$,
respectively, such that $r + s > 0$, $r + s = o(n)$, and
$\min(a, b) = \Omega(n)$. Then $T$ is elegant for all sufficiently
large $n$.
\end{proposition}

\begin{proof}
We split according to the parities of $r, s, a, b$.

\emph{Case 1: Not all four of $r, s, a, b$ are odd.}
Set $x = 1$; by~\eqref{eq:missing}, the missing sum is even if and only
if
\begin{equation}\label{eq:d3-parity}
  b + (r + 1) f(w) + (s + 1) f(u) \equiv 0 \pmod 2.
\end{equation}
We start from one of three integer seeds on $(A, w, u, B)$ with $U$ the
set of used vertex labels, $C$ the set of used edge sums, and a
bijection $\Z \setminus U \to \Z \setminus C$ sending $y \mapsto y + 1$
(\emph{shifted}) on the indicated set and $y \mapsto y$ (\emph{fixed})
elsewhere:
\begin{enumerate}
\item $(0, 2, -1, 1)$, no extra leaf, shifted $y < -1$ (gives parity
$b + s + 1$);
\item $(0, 3, -2, 1)$, no extra leaf, shifted $y < -2$ and $y = -1$
(gives parity $b + r + 1$);
\item $(0, 2, -2, 1)$, extra leaf $-1$ at $w = 2$, shifted $y < -2$
(gives parity $b$).
\end{enumerate}
If $r$ and $s$ differ in parity, seeds~(i) and~(ii) give opposite
parities in~\eqref{eq:d3-parity}. If $r, s$ are both odd and $b$ is
even, or both even and $b$ is odd, seed~(i) satisfies~\eqref{eq:d3-parity}.
If $r, s, b$ are all even, then $a$ is also even; reverse the spine if
needed so $r > 0$ and use seed~(iii).

Attach each remaining internal leaf greedily while preserving the
bijection $\Z \setminus U \to \Z \setminus C$: for a leaf at a positive
parent $p > 0$, take a fresh length-$p$ interval $[y, y + p)$ in the
shifted left tail, assign label $y$ to the leaf, and change
$(y, y + p)$ to fixed (the new sum $y + p$ and fixed rows match the
former outputs $y + 1, \dots, y + p$); for a leaf at a negative parent
$-p < 0$, take a fresh interval $[y - p, y]$ in the fixed right tail,
assign label $y$, and shift $[y - p, y)$. All used labels, sums, and
deviations from the two tails lie inside $[-R, R]$ for
$R = 5 + 4(r + s) = o(n)$, since we can take each new interval
immediately outside the current range and $|p|\le 3$. Restrict the bijection to unused integers in
$[-R - 1, R + 1]$ (giving shifted rows to leaves of $B$ and fixed rows
to leaves of $A$), then append remaining leaves of $B$ immediately to
the left and remaining leaves of $A$ to the right. The labels form an
interval of length $2m$ whose edge sums omit only its least element.
Reducing modulo $2m$ and translating finishes.

\emph{Case 2: $r, s, a, b$ are all odd.}
If $\max(a, b) \ge m$, delete $m$ leaves from a larger hub; the
remaining caterpillar has a rainbow bijection modulo $m$, so
\cref{lem:half-order} applies. Otherwise $a, b < m$. Orient the spine
so that $r \le s$ (and $b \le a$ if $r = s$). Set $t = m - b \ge 1$ and
$k = s - r + 1 \ge 1$; note that $t + 2k \ge 5$ (if $s > r$, then
$k \ge 3$ as $r, s$ are odd; if $s = r$, then $2b \le a + b = 2m - 4 -
2r \implies t = m - b \ge r + 2 \ge 3$).

Work in indices $i\in\Z_m$ for the even labels $2i\in\Z_{2m}$.
Use indices $(0, 2, -2, 1)$ on the spine and $-1$ on one leaf of $w$.
Take $b_E = b - 2k$ leaves of $B$ and $a_E = t + 2k - 5 \ge 0$ leaves
of $A$ in this coset. These counts are feasible since $k=o(m)$,
$b=\Omega(m)$ and $a-a_E=m-3s+r-1$. In index coordinates the core labels occupy $[-2, 2]$
with sums $[-1, 2]$, so placing the $b_E$ leaves of $B$ immediately
left of $-2$ and the $a_E$ leaves of $A$ immediately right of $2$
(total $5 + b_E + a_E = m$) covers all $m$ even labels and omits
exactly one even sum.

All remaining $m$ vertices are leaves, placed on the odd coset
$2i + 1$ ($i \in \Z_m$), where a parent with even label $2d$ shifts
index $i$ to $i + d$. The shift multiplicities are $r - 1$ copies of $+2$,
$s$ copies of $-2$, $2k$ copies of $+1$, and $a - a_E$ copies of $0$
(total $m$, since
$(r - 1) + s + 2k + (a - a_E) = a + b + r + s + 4 - m = m$). On $r - 1$ disjoint consecutive triples
$(j, j + 1, j + 2)$ apply shifts $(+2, 0, -2)$; on $k$ more disjoint
consecutive triples apply $(+1, +1, -2)$ (fitting since
$3(r - 1 + k) = 3s = o(m)$); apply shift $0$ to all remaining indices.
This covers all $m$ odd sums, leaving a single even missing sum.
Translating completes the proof.
\end{proof}

\section{Bulk reduction to finitely many hubs}\label{sec:bulk}

Let $I = I(T)$ denote the number of non-leaves of $T$, and list the
numbers of leaves adjacent to the non-leaves in non-increasing order as
$q_1 \ge q_2 \ge \dots \ge q_I$ (with $q_i = 0$ for $i > I$). Fix
\[
  a = 10^{-9}, \qquad D = 10^{11}, \qquad w = n^{1/D}.
\]

\begin{theorem}\label{thm:bulk}
There exist absolute constants $p_0$ and $N$ such that every tree $T$
of even order $n \ge N$ is elegant whenever either
\begin{enumerate}
\item $I \ge n^{1 - a}$ (dense non-leaf regime), or
\item $I \le n / w^{100}$ and $p\, q_p \ge n / w$ for some $p \ge p_0$
(spread leaf-count regime).
\end{enumerate}
Consequently, along any sequence of non-elegant trees of even orders
$n_k \to \infty$, passing to a subsequence yields a fixed integer
$h \ge 1$ and $h$ hubs with $q_i^{(k)} / n_k \to \lambda_i > 0$,
$\sum_{i=1}^h \lambda_i = 1$, and remaining vertex count $o(n_k)$.
\end{theorem}

\begin{proof}
We first verify the consequence. If a sequence of large non-elegant
trees avoids~(i) and~(ii), then $I < n / w^{100}$ and $i q_i < n / w$
for every $i \ge p_0$, so
\[
  n - \sum_{i = 1}^{p_0 - 1} q_i
  = I + \sum_{i = p_0}^I q_i
  \le \frac{n}{w^{100}} + \frac{n}{w} \sum_{i = 1}^n \frac{1}{i}
  = o(n).
\]
By compactness, pass to a subsequence along which each ratio
$q_i / n$ ($1 \le i < p_0$) converges to a limit $\lambda_i \in [0, 1]$;
the positive limits yield a fixed $h \in \{1, \dots, p_0 - 1\}$ with
$\sum_{i=1}^h \lambda_i = 1$.

We now establish~(i) and~(ii) by refining the dense and sparse
constructions of~\citep{Buc26} to enforce the parity
condition~\eqref{eq:parity}.

\paragraph{Part~(i): Dense non-leaf regime ($I \ge n^{1 - a}$).}
Put $b_0 = 10^{-4}$ and $b_1 = 10^{-8}$. For $b \in \{b_0, b_1\}$, set
$m_b = 3\lfloor n^{1 - b}/3\rfloor$, $\pi = m_b / n$,
$K = \lceil n^b\rceil$, $E = \lceil n^{1 - 100b}\rceil$, and
$M = \lceil n^{300b}\rceil$. Note that $2a < b_1$,
$2 m_{b_0} \le n^{1 - 5000 b_1}$, $n / M + K = o(E)$,
$KE = o(n \pi^4 / K)$, $E = o(n \pi^5)$, and
$O(E) + n^{3/5} = o(n^{1 - 50b})$. In both joint sampling arguments
of~\citep{Buc26}, the auxiliary good event allows failure probability
$1/2$ while the three existing exceptional events each have probability
at most $1/8$, leaving room to intersect with a fourth $o(1)$-failure
uniform event. More precisely, strengthen the event called $H$ in
\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DenseLeafJointSample.lean\#L397-L471}{\textit{Dense\allowbreak{}Leaf\allowbreak{}Joint\allowbreak{}Sample} 397--471} and \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DensePathBounds.lean\#L190-L302}{\textit{Dense\allowbreak{}Path\allowbreak{}Bounds} 190--302} before
invoking robust sampling. The estimates below hold uniformly in the
allowed coin probabilities, and simultaneously for all later requests.

\emph{Subcase 1a: Fewer than $n^{1 - 2a}$ distinct leaf parents.}
Work at scale $b = b_0$. In the path joint sample of~\citep{Buc26},
available single labels $Y \subseteq \Z_n$ and initial colour-pair
sites $Z \subseteq \Z_n$ (reserved colour pool $Z \cup (Z + 2)$) arise
from three independent raw Bernoulli channels with probabilities
$\le 1/4$ (second and third at least $\pi$): $u \in Y$ holds when
channel~$2$ is $1$ at $u$ and channel~$1$ is $0$ at
$u, u - 2, u - 4, u - 6$; $u \in Z$ holds when channel~$3$ is $1$ at
$u$ and $0$ at $u \pm 2$. These sufficient conditions follow from
\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/LeafStatistics.lean\#L113-L129}{\textit{Leaf\allowbreak{}Statistics} 113--129} and \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DensePathGeometry.lean\#L724-L726}{\textit{Dense\allowbreak{}Path\allowbreak{}Geometry} 724--726}.

Adjoin the uniform event that for all $A, B, C \in \Z_n$, there are
$\Omega(n \pi^5)$ parameters $t \equiv C \pmod 2$ such that
$t, 2t \in Y$ and $t + A, 2t + B, C + 3t \in Z$ with $t \neq 0$ and
pairwise colour differences outside $\{0, \pm 2\}$. Indeed, the slope
differences are $\pm 1, \pm 2$, ruling out $O(1)$ values of $t$; each
surviving trial tests $5$ positive and at most $14$ negative coin
flips (probability $\ge \pi^5 (3/4)^{14}$) and touches at most $19$
sites, each site appearing in at most $57$ trials. Greedily extracting
mutually disjoint trials from the $n/2 - O(1)$ candidates yields
$\Omega(n)$ independent trials; a Chernoff bound and a union bound over
the $n^3$ triples $(A, B, C)$ give failure probability $o(1)$.

Follow \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DensePathBranch.lean\#L628-L681}{\textit{Dense\allowbreak{}Path\allowbreak{}Branch} 628--681} through the execution of the path
stages (lines 482--521). In each of the $m_b/3$ disjoint six-edge
runs, the four even-indexed positions are assigned in an arithmetic
progression of step $2$. The resulting domain $S$ omits the two held
leaves and the three odd-indexed positions in each run. It includes
the two leaf parents $a_1,a_2$ (possibly equal). Its expense, the
number of labels in $Y$ plus the number of edge sums in
$Z\cup(Z+2)$, is at most $200E$.

Replace the held-leaf choice in \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DensePathBranch.lean\#L557-L586}{\textit{Dense\allowbreak{}Path\allowbreak{}Branch} 557--586}.
Put $C=C_2(S)$, $A=f(a_1)$ and $B=f(a_2)$. Exclude occupied reserve
sites from the five requests. Each such site eliminates only $O(1)$
parameters, so $O(E)=o(n\pi^5)$ choices are lost. Assign $t,2t$ to
the held leaves using a surviving parameter. Both labels and both
new sums are fresh in their respective sets, and $C+3t$ is unused as
a sum. As each leaf has degree one, \eqref{eq:Cj} updates $C_2$ to
$C+3t\equiv 0\pmod 2$. The expense is at most $200E+4\le 204E$.
All old labels agree, including the root and the prescribed run
positions, so the remaining restoration checks are unchanged.

Apply the closing step of \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DensePathBranch.lean\#L239-L280}{\textit{Dense\allowbreak{}Path\allowbreak{}Branch} 239--280}. It keeps the
labels outside the run interiors, as seen by retaining the agreement
conclusion in \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DensePathState.lean\#L507-L536}{\textit{Dense\allowbreak{}Path\allowbreak{}State} 507--536} and \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DensePathInventory.lean\#L209-L222}{\textit{Dense\allowbreak{}Path\allowbreak{}Inventory} 209--222}.
Any provisional positions relabelled inside the runs have degree two
and contribute zero to $C_2$. Thus the final missing sum is $C+3t$.

\emph{Subcase 1b: At least $n^{1 - 2a}$ distinct leaf parents.}
Use the choices in \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DenseLeafBranch.lean\#L448-L490}{\textit{Dense\allowbreak{}Leaf\allowbreak{}Branch} 448--490}. If some vertex $r$
has at least $2m_{b_0}$ neighbouring leaf parents, take $b=b_0$ and
use this vertex as the root. Otherwise take $b=b_1$. At the chosen
scale, first hold out a non-leaf $v$ with at most two non-leaf
neighbours and full degree $2\le d\le K$ (\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DensePathBounds.lean\#L676-L691}{\textit{Dense\allowbreak{}Path\allowbreak{}Bounds} 676--691}).
In the common-neighbour case $v\ne r$ by the bound on its non-leaf
neighbours. Mark $m_b$ leaf parents adjacent to $r$, excluding $v$.
In the other case choose $m_b$ leaf parents and a separate non-leaf
root $r$, excluding $v$ throughout. This is possible since
$m_{b_1}+2\le n^{1-2a}$, and every vertex then sees at most
$2m_{b_0}\le n^{1-5000b_1}$ marks. The root is unmarked in both cases.

Remove $v$, its direct leaves and one pending leaf per mark to form
the region $S$. Root the full tree at $r$. Build layers on this tree
with $N_T(v)$ forced into the layer core $L$
(\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DenseTreeParents.lean\#L569-L602}{\textit{Dense\allowbreak{}Tree\allowbreak{}Parents} 569--602}). The core contains $r$ and all vertices
of degree above $M$. Since there are at most $2n/M$ such vertices,
$|L|\le 2(3n/M+K+1)=o(E)$. Core vertices have level zero. Each
other vertex has level one more than its parent's, strictly below
$M$, and has at most one child in $L$.

On the independent $\operatorname{Bern}(\pi)$ draw-$2$ reserve pool
$R \subseteq \Z_n$ of \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DenseLeafJointSample.lean\#L431-L438}{\textit{Dense\allowbreak{}Leaf\allowbreak{}Joint\allowbreak{}Sample} 431--438},
adjoin the uniform event that for each prescribed
parity of $t$ and every list of $1 \le j \le 4$ affine forms
$a_i t + b_i$ ($1 \le |a_i| \le K$), at least $\Omega(n \pi^4 / K)$
choices of $t$ put all values in $R$: each site hits at most $4K$
trials, so each trial conflicts with fewer than $16K$ others; greedy
extraction from $n/2$ trials gives at least $n / (32K)$ independent
trials of success probability at least $\pi^4$, and a Chernoff and
union bound over polynomially many lists gives failure $o(1)$. Avoiding
$O(E)$ occupied sites loses only $O(KE) = o(n\pi^4 / K)$ trials.

\emph{Initial labels.}
When $d$ is odd and every even-degree vertex belongs to $L$, put
$s=|L\cap S|$ and add $s$ leaves of $S$ to $L$ with distinct
unmarked parents outside $L$, different from $v$ and having no
child in $L$. At most $2|L|+m_b+1=o(n^{1-2a})$ leaf parents are
excluded. Each added leaf becomes an isolated vertex of the initial
forest. Set its level to zero. No other level changes, and each of
the selected parents now has exactly one core child. Thus the layer
conditions still hold. The enlarged core satisfies
\[
  |L'|=|L|+s\le 2|L|\le E,\qquad |L'\cap S|=2s.
\]
Label $L\cap S$ in parent-first order starting with $f(r)=0$,
using even labels in $\{0,2,\ldots,4s-2\}$. At each step there is
at most one earlier neighbour, so at most $s-1$ used labels and
$s-1$ forbidden edge sums restrict the $2s$ choices. Give the
added leaves distinct unused labels below $4s$. This meets the
initial range bound $2|L'\cap S|$ in \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DenseStarOutcome.lean\#L233-L236}{\textit{Dense\allowbreak{}Star\allowbreak{}Outcome} 233--236}.
All even-degree vertices now have even labels. In all other cases
use the usual initial labelling with $f(r)=0$.

\emph{Stages and one possible change of label.}
Follow \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DenseLeafBranch.lean\#L390-L420}{\textit{Dense\allowbreak{}Leaf\allowbreak{}Branch} 390--420} and lines 208--240 with the chosen
layers and strengthened sample. The estimates on the number of
star centres and the total star quota apply to either layer core
(\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DensePathBounds.lean\#L647-L675}{\textit{Dense\allowbreak{}Path\allowbreak{}Bounds} 647--675}). In particular, the quota divided by
$n$ is at most $1-5\pi$, sufficient for the joint sample.
The early star and common-neighbour placements keep the initial
labels (\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DensePathCounts.lean\#L416-L444}{\textit{Dense\allowbreak{}Path\allowbreak{}Counts} 416--444}). The remaining vertices of $S$
are processed in batches of index
$2\,\mathrm{level}(x)+\mathbf{1}_{\{x\ \mathrm{marked}\}}$
(\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DenseBefore.lean\#L289-L330}{\textit{Dense\allowbreak{}Before} 289--330}). Each batch is independent, every member
sees at most two earlier neighbours, and the matching supply
applies to \emph{every} previous partial rainbow labelling
(\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DenseLeafStages.lean\#L589-L599}{\textit{Dense\allowbreak{}Leaf\allowbreak{}Stages} 589--599}).

Only when $d$ is odd and some even-degree vertex lies outside $L$
do we modify these stages. All such vertices lie in $S$. Choose
one, $z$, in the last batch containing one. If none wait for a
batch, choose $z$ among the early placements outside $L$. In that
case $z$ is at level one with no core child and hence has at most
one assigned neighbour at the end of the early placements
(\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DensePathBounds.lean\#L332-L335}{\textit{Dense\allowbreak{}Path\allowbreak{}Bounds} 332--335}, lines 366--386 and 402--408).
Immediately after completing the chosen batch, or the early
placements in the latter case, all other even-degree labels are
fixed. Replace $f(z)$ by $t$ of the parity forcing
\eqref{eq:parity}. Request $t$ and $t+f(h)$ for its at most two
assigned neighbours $h$ in $R$ outside the sites already used
there as labels or sums. The new sums are distinct by injectivity
of the neighbour labels. A label and a sum may coincide.

Here are the costs in the stage induction
(\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DenseLeafStages.lean\#L623-L696}{\textit{Dense\allowbreak{}Leaf\allowbreak{}Stages} 623--696}). Initially there are at most $E$
marks whose labels miss draw~$1$, and at most $2E+1$ forbidden
reserve sites including a dummy site. The total batch shortfall
is at most $40E$, rising to at most $42E$ on including conflicts
with the initial placements (\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DensePathCounts.lean\#L389-L399}{\textit{Dense\allowbreak{}Path\allowbreak{}Counts} 389--399}, lines
476--481 and \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DenseStarCost.lean\#L230-L252}{\textit{Dense\allowbreak{}Star\allowbreak{}Cost} 230--252}). Each unit of loss costs
at most three reserve sites and one missed mark. The single
change costs at most three more sites and one more missed mark,
even if $z$ is marked. If necessary remove $z$ from the matched
subset of its batch, counting this one extra miss. For an early
change use the revised labelling as the starting labelling of
the induction. In either case every new site has draw~$2$ while
all later ordinary blocks avoid draw~$2$, so their conflict
counts cannot increase. The budget $150E$ suffices throughout
since $2E+1+3\cdot42E+3\le150E$ and
$150E(3+K)+2(1+K)\le n\pi^4/2$ for large $n$.

\emph{Inserting the held vertex.}
In all cases put $C=C_1(S)$ and assign $t$ to $v$. Request
\[
  t,\qquad t+f(h)\quad(h\in N_T(v)\cap S),\qquad
  c=C-(d-1)t
\]
in $R$ outside the occupied reserve sites. There are at most
four requests. If $d$ is even require $t\equiv C\pmod 2$.
If $d$ is odd then $C$ is already even. Exclude coincidences of
$c$ with the new sums, costing at most $2d\le2K$ additional
parameters by the slope difference $d$. Thus $c$ is even and
unused. Attach the direct leaves of $v$ one at a time with label
and sum in $R$, avoiding $c$ and used sites by the same event
for two forms of slope one. These leaves cost at most $2K$ sites
and do not change $C_1$.

Apply \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DensePathDistance.lean\#L389-L400}{\textit{Dense\allowbreak{}Path\allowbreak{}Distance} 389--400} with budget $300E$. The root
has label zero, the distinct marks have nonzero labels, and
there are at most $E+42E+1$ missed marks and $150E+4+2K$
forbidden reserve sites including $c$. The sample still meets
the original requirements and $600E+n^{3/5}\le n^{1-50b}$.
The completion retains every label outside the pending leaves,
so the missing sum is $c$ as required.

\paragraph{Part~(ii): Spread leaf-count regime ($I \le n / w^{100}$ and
$p\, q_p \ge n / w$ for $p \ge p_0$).}
We adapt the active stage of \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/RemainingCases.lean\#L723-L807}{\textit{Remaining\allowbreak{}Cases} 723--807}, whose
zero-based rank is $p-1$. By \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/MissingVertex.lean\#L23-L26}{\textit{Missing\allowbreak{}Vertex} 23--26} choose a non-leaf
$v$ having at most $2$ non-leaf neighbours and
$d=\deg_T(v)\le 8n/I$. If $T$ has any even-degree vertex, pick one,
$z$, taking $z = v$ whenever $d$ is even. Delete $v$ from the skeleton,
root the resulting forest and mark the survivors of the original
top $p$ leaf parents. Add a mark whenever a vertex has at least two
marked children. Each addition merges at least two marked components,
so the final marked forest has at most $2p$ vertices and degree sum
below $4p$. At most $4p/9$ marks have degree at least nine in that
forest. Among the original $p$ parents, excluding these marks, $v$
and $z$ (if present) leaves at least $5p/9-2$ candidates.

Partition these candidates into \emph{four} classes according to
(bipartition class of $T$) $\times$ (parity of full degree $\deg_T$).
The largest class has size at least $5p / 36 - 1/2 > p / 8$ for large
$p$. Pick $4 D M_0$ vertices ($M_0 = \lfloor p / (32D)\rfloor$) from
this single class and group them into ordered quadruples indexed
by digit $0\le j<D$ and copy $1\le k\le M_0$. These vertices are
independent and have leaf quotas at least $n/(pw)\ge w^{99}$,
since $p\le I$. Use the uniform distribution $\mu$ on these slots,
extended by zero to other parents (\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteGroupModel.lean\#L635-L641}{\textit{Palette\allowbreak{}Group\allowbreak{}Model} 635--641}).
As $4DM_0\ge p/16$ for $p\ge64D$, its largest mass is at most $16/p$.
For the labels $(X,Y,Z,W)$ of each quadruple impose
$(Y-X)+(W-Z)=r^j\pmod n$ where $r=\lfloor w\rfloor+1$.
Because all four vertices in every quadruple have the \emph{same}
full-degree parity, the contribution of each quadruple
to~\eqref{eq:parity} is deterministic before any random choice: it is
$0$ if the class has odd degree, and $r^j \bmod 2$ if the class has
even degree.

Use the schedule of \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteProbeScales.lean\#L379-L395}{\textit{Palette\allowbreak{}Probe\allowbreak{}Scales} 379--395}, lines 420--488.
First take the ungrouped marks singly in increasing depth, then
each quadruple as one batch, then all remaining vertices of the
forest singly in increasing depth. Each batch of size $u$ creates
at most $8u$ edges. Indeed, the grouped vertices see only earlier
marks, while an unmarked vertex sees at most its parent and one
marked child. Prescribe even labels at all even-degree singletons
except $z$, whose prescribed parity cancels the known total from
the quadruples. When $z=v$ defer its prescription until insertion.
If no even-degree vertex exists, \eqref{eq:parity} is automatic.

At each batch propose a uniform triple $(X,Y,Z)\in\Z_n^3$ and
take $W=\delta+X+Z-Y$, where $\delta=r^j$ for a quadruple and
$0$ otherwise. A singleton uses one slot. Test all four labels for
distinctness and freshness, and all actual new sums for distinctness
and freshness. Require both $Y-X$ and $W-Z$ to avoid the exceptional
set of \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/Segments.lean\#L159-L164}{\textit{Segments} 159--164} of size at most $Dr^2(2r+1)$. This ensures
that a segment of either increment and one of step $r^j$, each
with indices $0,\ldots,r$, intersect in at most one point for any
translates and digit $j$.

There are at most $4I+32I+16+32^2$ collision tests. Each tests a
single coordinate or a difference of distinct coordinates against
a fixed value. Sums using the same slot at distinct neighbours
are automatically distinct. Each tested expression and both
increments are uniform (\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteExposure.lean\#L29-L40}{\textit{Palette\allowbreak{}Exposure} 29--40}, lines 113--144).
Thus, at every supported history, the total probability of
rejection before the singleton parity test is at most
\[
  (36I+1040+2Dr^2(2r+1))/n=o(1).
\]
The prescribed parity in a singleton's actual slot excludes half
of the \emph{unconditioned} proposals. By the union bound at least
$1/4$ of all proposals survive all tests for large $n$. Condition
on their acceptance. At unsupported histories use uniform proposals.
Every nonnegative test then has conditional expectation bounded by
four times its uniform expectation. At every supported history the
rainbow and increment conditions follow inductively from acceptance.

These are precisely the two properties of the law used in
\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteCoreTail.lean\#L108-L127}{\textit{Palette\allowbreak{}Core\allowbreak{}Tail} 108--127}. Substitute this law at lines 325--326
of \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteCoreTail.lean\#L289-L404}{\textit{Palette\allowbreak{}Core\allowbreak{}Tail} 289--404}. Its supported histories retain our
parity requirements. The argument there and \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/RemainingCases.lean\#L280-L335}{\textit{Remaining\allowbreak{}Cases} 280--335}
give both directed segment estimates with the original constants
and the same occupancy bounds. Specifically, take the auxiliary
slope $-(d-1)$. The probes are its translated images of $\Z_n$ and
the difference sets
$\{x+i r^j-\ell h:0\le i,\ell\le r\}$ for arbitrary $x,h$ and
digits $j$ (\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteProbeScales.lean\#L842-L850}{\textit{Palette\allowbreak{}Probe\allowbreak{}Scales} 842--850}, lines 919--922).
For each probe of size $s$ the total number of occupied labels
and occupied sums in it is at most $36wIs/n+144D$, since
$\log n/\log w=D$. The difference probes have size at most
$(r+1)^2$, giving the required bound $B=1+144D$ for large $n$.
Here $r\le 2w$ and $I\le n/w^{100}$ also ensure
$2(36I+1040)\le n$, $8Dr^2(2r+1)\le n$ and $2D+1<n^2$.

Finally, insert the held vertex $v$ with label $t \in \Z_n$ of the
prescribed parity when $z=v$ and arbitrary parity otherwise.
Let $C$ be $C_1$ on the labelled forest. The candidate missing
sum $c=C-(d-1)t$ ranges over one affine probe of size
$s=n/\gcd(n,d-1)\ge I/8$, with $n/s$ preimages per value
(\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteMissingBudget.lean\#L16-L27}{\textit{Palette\allowbreak{}Missing\allowbreak{}Budget} 16--27}, lines 51--88). Occupied labels
and collisions of the at most two new sums with old sums
exclude at most $3I$ choices. Each coincidence of $c$ with a
new sum is a congruence of slope $d$ and costs at most $d$ more.
Including coincidences of $c$ with old sums, at most the following
number of choices are forbidden
\[
  3I + \Bigl(\frac{36 w I s}{n} + 144D\Bigr)\frac{n}{s} + 2d
  \le 3I + 36wI + (1152D + 16)\frac{n}{I}
  < \frac{n}{2}
\]
for sufficiently large $p_0$ and $n$, leaving a valid choice of $t$ of
the required parity. In fact $wI/n\le w^{-99}$ and $I\ge p_0$.

Continue at \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/RemainingCases.lean\#L778-L807}{\textit{Remaining\allowbreak{}Cases} 778--807}. Adding one occupied label,
at most two sums and the reserved colour increases the
difference-probe bound for active shifts to $B+1$ and costs at most
$3(16/p)(B+1)$ in the directed segment estimates. The slots are
unchanged, and their shifts are distinct by injectivity. The
path weights obey $n\mu_i/(16w)\le q_i$ by the quota bound above.
All active parents have quota at least $w^{64}$ by definition.
Together these give the input for \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/RemainingCases.lean\#L908-L942}{\textit{Remaining\allowbreak{}Cases} 908--942}.
The prelabelled set after the inactive leaves has size at most
$2n/w^{36}$. The catalogue cost is $O_D(r\log n)=o(w^2)$,
$n<r^D$, and the path budget holds uniformly on enlarging $p_0$
(\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteFinishPreliminary.lean\#L527-L559}{\textit{Palette\allowbreak{}Finish\allowbreak{}Preliminary} 527--559} and \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/RemainingCases.lean\#L960-L993}{\textit{Remaining\allowbreak{}Cases} 960--993}).
The rounding and switching argument uses the prelabelling as
its fixed old assignment (\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteRoundAndSwitch.lean\#L535-L541}{\textit{Palette\allowbreak{}Round\allowbreak{}And\allowbreak{}Switch} 535--541} and
\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteFinish.lean\#L9-L19}{\textit{Palette\allowbreak{}Finish} 9--19}). Hence the final rainbow bijection retains
all non-leaf labels and satisfies~\eqref{eq:parity}. Translation
gives an elegant labelling.
\end{proof}

\section{Three or more hubs \texorpdfstring{($h \ge 3$)}{(h >= 3)}}\label{sec:many-hubs}

\begin{theorem}\label{thm:many-hubs}
Let $h \ge 3$ be fixed, and let $(T_k)_{k \ge 1}$ be a sequence of
trees of even order $n_k = 2m_k \to \infty$ having $h$ hubs whose
adjacent-leaf counts satisfy $q_i^{(k)} / n_k \to \lambda_i > 0$ with
$\sum_{i=1}^h \lambda_i = 1$. Then $T_k$ is elegant for all
sufficiently large $k$.
\end{theorem}

\begin{proof}
Suppose there are infinitely many exceptions and restrict to
these. Write $n=2m$, and order the hubs so that
$\lambda_1 \ge \lambda_2 \ge \dots \ge \lambda_h > 0$; in particular
$\lambda_3\le 1/3$. Set $\lambda=\lambda_1$ and
$u=n-\sum_{i=1}^h q_i=o(n)$, where the $q_i$ are the original
hub quotas. Pass to a subsequence on which the number of non-leaves
is constant or tends to infinity. We first extract, on a further
infinite subsequence, the following integer data from~\citep{Buc26}
before modular quota rotations. There are fixed positive integers
$B,a_1,\ldots,a_s$ and an injective partial integer labelling
of each tree. The first three hubs have labels $0,-a_1,B$ in
that order and all other hubs have negative labels.
\begin{enumerate}
\item The used vertex labels form a set $X \subseteq [L, H] \cap \Z$ of
span $H - L = o(n)$, and the used edge sums are distinct and precisely
$X \setminus \{z\}$ for some $z \in X$ such that $z - jB \notin X$ for
every integer $j \ge 1$.
\item All remaining unlabelled vertices are leaves attached to parents
labelled $0, B, -a_1, \dots, -a_s$, with remaining counts
$q_0, q_B, r_1, \dots, r_s$ satisfying $q_0 / n \to \lambda$ and
\begin{align*}
  D &:= B q_B - \sum_{i=1}^s a_i r_i,
  &
  \frac{D}{n} &\longrightarrow W, \\
  0 &< W \le \lambda_3 \le \lambda,
  &
  W &\le \frac{1}{3}.
\end{align*}
\end{enumerate}

\emph{Extraction of the integer data.}
Designate all non-leaves if their number is constant and only the
$h$ hubs otherwise. In the first case give each extra designated
vertex limiting weight zero since its leaf count is at most $u$.
The palette of \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/PaletteRouting.lean\#L329-L376}{\textit{Palette\allowbreak{}Routing} 329--376} applies to the weights
in either case. With $c_i$ the fixed labels at designated vertices
beyond the first three and $\mu_i$ their weights, it gives
\[
  0<W=B\lambda_3-a_1\lambda_2+\sum_i c_i\mu_i
      \le\lambda_3\le\lambda .
\]
For a growing skeleton use the specific choice inside
\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/ProfileRankSeed.lean\#L200-L294}{\textit{Profile\allowbreak{}Rank\allowbreak{}Seed} 200--294}. The upper bound $\lambda_3$ follows
from the palette's displacement inequality before the proof
weakens it to a positive margin. Consuming $o(n)$ designated
leaves changes the displacement by $o(n)$ since every designated
label is fixed. Zero remaining counts are allowed.

For a constant number of non-leaves, code the designated vertices
as in \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/BoundedProfile.lean\#L575-L635}{\textit{Bounded\allowbreak{}Profile} 575--635}. Both the second and third piles
are linear, the full displacement is $Wn+o(n)$, and the margin
coefficient $B\lambda-(B-1)W$ is at least $\lambda>0$.
Thus the fixed routing requirements at lines 310--321 hold
eventually. The construction in \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/BoundedProfile.lean\#L323-L522}{\textit{Bounded\allowbreak{}Profile} 323--522} uses
only a bounded number of leaves at the second and third hubs
and has fixed label range. Its range and progression checks
give property~(i) even when $z$ is not the least label.

For a growing skeleton, $u/q_i\to0$ at every hub, giving the
profile in \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/HubProfile.lean\#L11-L21}{\textit{Hub\allowbreak{}Profile} 11--21}. Use the dichotomy of
\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/OrdinaryHeavy.lean\#L221-L224}{\textit{Ordinary\allowbreak{}Heavy} 221--224}. Its first case is that, for some fixed
threshold, the proportion of non-hub non-leaves with more than
that many leaves is eventually below the specified constant.
\begin{itemize}
\item In this case use the allocation and leaf supply of
\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/BranchSingle.lean\#L576-L582}{\textit{Branch\allowbreak{}Single} 576--582} with the construction in
\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/DenseLastCase.lean\#L507-L521}{\textit{Dense\allowbreak{}Last\allowbreak{}Case} 507--521} and lines 759--770. The resulting integer
table (\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/BranchSingle.lean\#L274-L286}{\textit{Branch\allowbreak{}Single} 274--286}) covers all $u$ vertices outside the
piles, has the prescribed hub values, spans $O(u)$ and uses
$O(u)$ leaves per hub. The passage to actual integer labels at
lines 409--465 identifies the remaining leaves and shows that
the least label is the unique missing sum.
\item Otherwise \href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/ReservoirEnvelope.lean\#L826-L845}{\textit{Reservoir\allowbreak{}Envelope} 826--845} supplies infinitely
many indices. At those indices the construction at lines
645--733 gives the prescribed hub labels, the least label
missing and span $O(u)$. The guard count and unused-vertex
identity there consume at most $2u$ leaves of the positive hub
and none of the other hub leaves. The remaining vertices
are exactly the unused leaves of these hubs
(\href{https://github.com/mbucic4/harmonious-trees-lax/blob/32df011ea054f088c1826c9bcc670ef57b4dfa37/proofs/Lax902677Proofs/Core/ReservoirHubQuotas.lean\#L296-L347}{\textit{Reservoir\allowbreak{}Hub\allowbreak{}Quotas} 296--347}).
\end{itemize}
In both cases minimality of $z$ excludes every $z-jB$ for $j\ge1$.
This proves the asserted extraction.

\emph{Completion.}
We complete the remaining leaves across two parity classes of $m$
coordinates each, ultimately mapping coordinate $x$ in class
$\epsilon \in \{0, 1\}$ to $2x + \epsilon \pmod{2m}$ (so the existing
core $X$ sits on the even class $\epsilon = 0$, and placing a leaf of
shift $c$ at coordinate $x$ in class $\epsilon$ sends label $2x +
\epsilon$ to edge sum $2(x + c) + \epsilon$, represented as an arrow
$x \to x + c$ inside class $\epsilon$).

For each $1 \le i \le s$, form $\lfloor r_i / B\rfloor$ \emph{rotation
blocks}, each consisting of $B$ leaves of shift $-a_i$ and $a_i$ leaves
of shift $+B$. The total number of $+B$ leaves needed is at most
$\frac{1}{B}\sum_i a_i r_i = q_B - D / B < q_B$ for large $n$. Each
block permutes any integer interval of length $B + a_i$ bijectively
(applying $+B$ to the first $a_i$ coordinates and $-a_i$ to the last
$B$). Since $|X|=o(n)$ and $|X|+q_0+q_B+\sum_i r_i=n$, the combined
length of all rotation blocks is
\[
  R = \sum_{i=1}^s (B + a_i) \lfloor r_i / B\rfloor
  = \Bigl(1 - \lambda - \frac{W}{B} + o(1)\Bigr) n.
\]
The unreserved negative leaves have bounded total magnitude
$N = \sum_{i=1}^s a_i (r_i \bmod B) \le (B - 1)\sum_{i=1}^s a_i = O(1)$,
leaving $b = (D + N) / B$ unreserved $+B$ leaves.

\paragraph{Odd class ($\epsilon = 1$).}
Place a maximal prefix of rotation blocks of combined length
$R_o \le m$ consecutively in $[0, R_o - 1] \subseteq [0, m - 1]$.
Because individual block lengths are bounded, the remaining block
length is $R - R_o = \max(0, R - m) + O(1)$.

\paragraph{Even class ($\epsilon = 0$).}
From the multiset of unreserved shifts ($b$ copies of $+B$ and
$r_i \bmod B$ copies of $-a_i$), repeatedly extract minimal nonempty
zero-sum submultisets until none remain. Each extracted submultiset
defines a simple directed cycle by taking partial sums in any
order. An earlier repetition would contradict minimality. Their
combined positive jump is at most $N$, so place them in disjoint
intervals of combined width $O(1)$ strictly above $H$, followed
consecutively by all remaining rotation blocks of combined length
$R - R_o$.

The surviving zero-sum-free multiset of unreserved shifts still sums to
$D > 0$. Order it with all $+B$ shifts first, followed by the negative
shifts; its partial sums $0 = P_0, P_1, \dots, P_t = D$ are pairwise
distinct, strictly positive for $j \ge 1$, and bounded above by
$D + N$. For $1 \le j \le t$, place an arrow $z - P_j \to z - P_{j-1}$
(using a leaf of shift $P_j - P_{j-1}$ at coordinate $z - P_j$). For
the initial $+B$ steps, $z - jB \notin X$ by property~(i); for the
negative tail, $P_j \ge D > H - L$ for large $n$, so $z - P_j < L$,
also disjoint from $X$. All new initial coordinates lie below $z\le H$,
disjoint from the cycles and blocks placed above $H$. These arrows
cover $z$ as a sum and leave only $z - D$ uncovered.

Every occupied coordinate on the even class lies inside an interval of
length at most $(H - L + 1) + (D + N) + O(1) + (R - R_o)$. Dividing by
$n$ yields
\[
  \limsup_{n \to \infty} \frac{\text{span}}{n}
  \le W + \max\Bigl(0,\ \frac{1}{2} - \lambda - \frac{W}{B}\Bigr)
  < \frac{1}{2},
\]
because $W \le 1/3 < 1/2$ and
$\frac{1}{2} - \lambda + (1 - 1/B) W \le \frac{1}{2} - \lambda / B <
\frac{1}{2}$ (using $W \le \lambda$). Thus reduction modulo $m$ is injective on the occupied
even coordinates, which include every used sum in that class.
Embedding both
classes via $2x + \epsilon \pmod{2m}$ and assigning all $q_0$ vacant
residues of $\Z_{2m}$ to leaves of the $0$-hub produces a rainbow
bijection omitting the even residue $2(z - D)$. Translating by $D - z$
yields an elegant labelling, contradicting the choice of exceptions.
\end{proof}

\section{Two hubs with caterpillar structure \texorpdfstring{($d \ge 4$)}{(d >= 4)}}\label{sec:cat}

Unless otherwise specified in \cref{sec:cat,sec:off-path}, $T$ has even order $n = 2m \to
\infty$, with two hubs $A, B$ having leaf counts $q_A, q_B = m + o(m)$
and $d = \dist_T(A, B)$.

\subsection{Distance four caterpillars}

\begin{proposition}\label{prop:d4-cat}
Let $T$ be a caterpillar on spine $(A, u, v, w, B)$ with leaf counts
$q_A, p_1, p_2, p_3, q_B$, even order $2m \to \infty$, and
$q_A, q_B = m + o(m)$. Then $T$ is elegant for all sufficiently large
$m$.
\end{proposition}

\begin{proof}
Set $s = m - q_B$ and $d_i = p_i + 1$ ($i = 1, 2, 3$); then
$|s| + d_1 + d_2 + d_3 = o(m)$. We first describe a \emph{cyclic path
construction} modulo $M$: assign the spine $(A, u, v, w, B)$ labels
\[
  0,\quad x = M + 1 - y,\quad y,\quad z,\quad 1
\]
subject to $2 \le c < z < y < x < y + z < M$ and $z + 1 < y$. The four
spine edges use colours $x, 1, y + z, z + 1$. Assign leaves of $B$ to
the three half-open integer intervals $[c, z)$, $[z + 1, y)$, and
$[y + z, M)$ (shifting each by $+1 \pmod M$), and assign all other free
labels (in particular $(1, c)$ and $(x, y + z)$) to leaves of $A$
(unchanged). This gives a rainbow bijection modulo $M$ omitting
precisely $c$, using $T = M - 1 - z - c$ leaves at $B$.

\emph{Case 1: $p_1 + p_3 > 0$ or $p_1 - p_2$ is odd.}
Reverse the spine if necessary so that $p_3 > 0$ whenever
$p_1 + p_3 > 0$. Take $M = m$ and $y = \lfloor m / 2\rfloor - 1$ (so
$x - y \in \{3, 4\}$). Put $\theta = 0$ if $d_1 - d_2$ is even and
$\theta = 1/2$ if $d_1 - d_2$ is odd; by hypothesis either
$d := d_3 \ge 2$ or $\theta = 1/2$. Choose $z = \operatorname{round}(tm)$
so that the least nonnegative residue
\begin{equation}\label{eq:d4-c}
  c \equiv s - d_1 + (d_1 - d_2) y - d_3 z \pmod m
\end{equation}
satisfies $c / m = \{\theta - dt\} + o(1) \in (0, t)$ with uniform
positive margins (hence $2 \le c < z < y < x < y + z < m$ and
$T, m - T = \Omega(m)$):
\begin{itemize}
\item if $d < 10$ and $\theta = 0$ ($d \ge 2$), take
$t = \frac{2d + 1}{2d(d + 1)}$ (midpoint of $(\frac{1}{d+1}, \frac{1}{d})$,
giving $\{\theta - dt\} = \frac{1}{2(d+1)} < t$);
\item if $d < 10$ and $\theta = 1/2$ ($d \ge 1$), take
$t = \frac{2d + 1}{4d(d + 1)}$ (midpoint of $(\frac{1}{2d+2},
\frac{1}{2d})$, giving $\{\theta - dt\} = \frac{1}{4(d+1)} < t$);
\item if $d \ge 10$, pick $t \in [1/4, 2/5]$ with
$\{\theta - dt\} = 1/8$ (possible since $d(2/5 - 1/4) \ge 1.5 > 1$).
\end{itemize}
Double all labels into the even coset of $\Z_{2m}$, omitting only the
even sum $2c$. Exactly $m$ leaves remain (all internal leaves plus the
remaining leaves of $A$ and $B$). Record each remaining leaf's
undoubled parent label as a token $b_i \in \Z_m$; their sum modulo $m$
is
\[
  (q_B - T) + p_1 x + p_2 y + p_3 z
  \equiv d_1 - s + c + (d_2 - d_1) y + d_3 z
  \equiv 0 \pmod m
\]
by~\eqref{eq:d4-c}. By Marshall Hall's permutation
theorem~\bothcite[-0.4cm]{Hal52}, there exists a bijection
$i \mapsto a_i \in \Z_m$ such that $i \mapsto a_i + b_i$ is also a
bijection on $\Z_m$. Assigning label $2 a_i + 1$ to the $i$-th remaining
leaf covers every odd residue as an edge sum. Translating by $-c$
finishes.

\emph{Case 2: $p_1 = p_3 = 0$ and $p_2$ is even.}
Apply the cyclic path construction directly at $M = 2m$ with $y = m$
and $x = m + 1$. Choose $z = 2m / 3 + O(1)$ of the parity making
$c = m + s - 1 - z$ even; then $T = m - s = q_B$. For $p_2 / 2$
distinct integers $j \in [2, c)$ (available since $c = m/3 + o(m)$ and
$p_2 = o(m)$), move the pair of leaves $\{j, j + m\}$ from $A$ to $v$
(label $m$); both labels lie in $A$'s intervals $(1, c)$ and
$(x, y + z)$, and at $v$ their edge sums simply swap. The sole missing
sum remains the even residue $c$, and translating finishes.
\end{proof}

\subsection{Distance \texorpdfstring{$d \ge 5$}{d >= 5} with all internal degrees odd}

The following exact proposition requires no asymptotic threshold.

\begin{proposition}\label{prop:cat-odd}
Every caterpillar $T$ with spine $v_0, v_1, \dots, v_d$ ($d \ge 2$) in
which every internal spine vertex $v_i$ ($0 < i < d$) has an odd number
$p_i$ of pendant leaves is elegant.
\end{proposition}

\begin{proof}
By the standard caterpillar rainbow bijection, $T$ is elegant unless
$n = |V(T)|$ and both bipartition classes are even. If $d = 2r$ is even,
the bipartition class containing $v_0$ has size
$(r + 1) + \sum_{j = 0}^{r - 1} p_{2j + 1} \equiv 2r + 1 \equiv 1
\pmod 2$, so $T$ is already elegant.

Assume therefore that $d = 2r + 1 \ge 3$ is odd and both bipartition
classes are even; reorient so that $p_0 \le p_d$. Delete the $p_0$
leaves at $v_0$ and the $p_d$ leaves at $v_d$, keeping $v_0$ and $v_d$.
In the surviving caterpillar, the bipartition classes $X \ni v_0$ and
$Y \ni v_d$ have odd sizes
$a = (r + 1) + \sum_{j=1}^r p_{2j-1}$ and
$b = (r + 1) + \sum_{j=1}^r p_{2j}$. Hence $p_0$ and $p_d$ are
odd and $N = p_0 + p_d \ge 2$ is even.

Order $X$ and $Y$ by first appearance along the standard caterpillar
traversal from $v_0$ to $v_d$. Since $p_1 \ge 1$, both $X[0] = v_0$ and
$X[1]$ (the first leaf at $v_1$) are leaves adjacent solely to $v_1$ in
the surviving caterpillar. Assign $X$ the labels
$0, -1, 1, 2, \dots, a - 2$ (swapping the first two entries of
$[-1, a - 2]$) and assign $Y$ the labels $-b - 1, -b, \dots, -2$; then
$f(v_0) = 0$ and $f(v_d) = -2$. The used labels form $[-b - 1, a - 2]$
and the used edge sums form $[-b - 2, a - 4]$. Put $E = -b - 2$ (odd).
The $N$ remaining residues modulo $n$ are $F = [a - 1, E + n]$. Assign
all $N / 2$ elements of $F$ of odd parity (matching $E$) to leaves of
$v_d$ (shift $-2$): this supplies the odd missing sum in
$\{a - 3, a - 2\}$ and avoids $E + n \equiv E \pmod n$. Among the
$N / 2$ even elements of $F$, assign the smallest $p_d - N/2 \ge 0$
(using $p_d \ge p_0$) to leaves of $v_d$ and the rest to leaves of
$v_0$ (shift $0$). Writing $h=p_d-N/2$, the shifted even labels
fill $a-3,a-1,\dots,a-3+2(h-1)$, an empty list for $h=0$.
The unshifted even sums begin at $a-1+2h$. Thus only the even sum
$a-3+2h$ is omitted, and translation yields an elegant labelling.
\end{proof}

\subsection{Integer completion and stretched caterpillars \texorpdfstring{($d \ge 5$)}{(d >= 5)}}

We now formulate a flexible integer completion framework for two hubs
that covers both stretched caterpillars (\cref{thm:two-hubs}(i)) and
bounded-skeleton off-path trees (\cref{thm:two-hubs}(ii)).

Give the two hubs labels $0$ and $1$. Call an injective integer
labelling $f$ of a subtree $S$ containing both hubs \emph{suitable} if
its sorted vertex labels $u_1 < u_2 < \dots < u_l$ have exactly one
edge sum in each half-open interval $(u_i, u_{i + 1}]$
($1 \le i < l$). Two elementary operations apply to any suitable
subtree $S$:
\begin{itemize}
\item \emph{Parity-free extension:} To attach a new vertex $w$ to an
already-labelled vertex of label $a$, choose
$x \in \{u_1 - a - 1, u_1 - a\}$ if $a > 0$ (so $x < x + a \le u_1$),
or $x \in \{u_l - a + 1, u_l - a + 2\}$ if $a \le 0$ (so
$u_l < x + a \le x$). The span increases by at most $|a| + 2$,
suitability is preserved, and the parity of $x$ may be chosen freely.
\item \emph{Gap completion:} Once all non-hub-leaf vertices form a
suitable subtree of span $O(s) = o(n)$ and $q_A, q_B = \Theta(n)$, for
each gap $(u_i, u_{i + 1}]$ containing edge sum $c$, place all integers
in $(u_i, c)$ at leaves of hub $0$ and all integers in $[c, u_{i + 1})$
at leaves of hub $1$. Place remaining leaves of hub $1$ consecutively
left of $u_1$ and remaining leaves of hub $0$ consecutively right of
$u_l$. The labels fill $n$ consecutive integers and the edge sums omit
only the least integer, giving a rainbow bijection modulo $n$. Choosing
the parities of the non-hub even-degree vertices to satisfy
\eqref{eq:parity} yields an elegant labelling after translation.
\end{itemize}

\begin{theorem}\label{thm:two-hubs}
Let $(T_k)$ be a sequence of trees of even order $n = 2m \to \infty$
whose two hubs have leaf counts $p, q = \Theta(n)$, remaining order
$s = n - p - q = o(n)$, distance $d$ between the hubs, and at least one
non-hub vertex of even degree in $T_k$. Then $T_k$ is elegant for all
sufficiently large $k$ in each of the following cases:
\begin{enumerate}
\item every non-leaf of $T_k$ lies on the hub path, and $d \ge 5$ may
be bounded or growing;
\item the total number of non-leaves of $T_k$ is bounded and at least
one non-leaf lies outside the hub path.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of \cref{thm:two-hubs}(i)]
For even $d \ge 6$, temporarily suppress the first internal vertex
immediately after hub $0$ (along with its pendant leaves) and join its
two spine neighbours by an edge, obtaining an odd-length spine of length
$2k + 1 = d - 1 \ge 5$ ($k \ge 2$). For odd $d \ge 5$, keep the
original spine. We may also temporarily withhold up to two pendant
leaves at the first internal vertex $B_J$ of the resulting odd spine,
as chosen below.

Traverse the odd spine from hub $0$ ($A_0$) to hub $1$ ($B_0$), listing
all retained pendant edges at each internal vertex before the next spine
edge. Index the bipartition class of $A_0$ forward by first appearance
as $A_0, \dots, A_I$, and the class of $B_0$ backward by first
appearance as $B_J, \dots, B_0$ ($I, J \ge k \ge 2$). The traversed
edges $A_i B_j$ step from $(0, J)$ to $(I, 0)$, increasing $i - j$ by
$1$ at every step, so there is a unique equal-index edge $A_h B_h$
($h \ge 1$). Note that withholding leaves at $B_J$ does not change $J$,
since those leaves lie in the $A$-class.

Set $K = 64$ and assign
\[
  x_i = -K i - a_i \quad (a_0 = 0),
  \qquad
  y_j = 1 + K j + b_j \quad (b_0 = 0),
\]
with offsets $a_i, b_j \in [13, 22]$ for $i, j > 0$ and the single
coupling $a_h = b_h$. This is automatically suitable: edge $A_h B_h$
has sum $1 \in (0, 1]$; an edge with $j - i = l > 0$ has sum
$1 + Kl + (b_j - a_i) \in (y_{l - 1}, y_l]$ (exact equality $y_l$ if
$i = 0$, and $|b_j - a_i| \le 9 < 13 \le b_l$ otherwise); symmetrically
an edge with $i - j = l > 0$ has sum in $(x_l, x_{l - 1}]$.

Let $t$ be the number of retained leaves at $B_J$. For even $d$, if
initially $t = J - 1$, withhold one leaf at $B_J$ so $t = J - 2$.
For odd $d$ the full range $[13,22]$ suffices, including when
$t=J-1$. For even $d$ restrict the offsets as follows. In either case
the non-hub parities are independent except on the coupled pair
$\{A_h,B_h\}$, whose parities are opposite.
\begin{itemize}
\item if $t \ge J$: $a_i \in \{13, 14\}$ ($i \neq h$),
$b_j \in \{17, 18\}$ ($j \neq h$), and $a_h = b_h \in \{21, 22\}$;
\item if $t \le J - 2$: $a_i \in \{13, 14\}$ ($i \neq h$),
$b_j \in \{21, 22\}$ ($j \neq h$), and $a_h = b_h \in \{17, 18\}$.
\end{itemize}
When $d$ is even, reinsert the suppressed first internal vertex by
subdividing edge $(0, y_J)$ into $0 - z - y_J$ with
$z \in \{-K + 2, -K + 3\} = \{-62, -61\}$. In the first regime $h = J$
and the edge with $i - j = 1$ is $(J + 1, J)$; in the second regime
$h < J$ and the edge with $i - j = 1$ is $(h + 1, h)$ or $(h, h - 1)$
(in the latter case $h - 1 \ge 1$ since $B_0$ appears only on the last edge and
$I \ge 2$). In both regimes $b_j - a_i \ge 3$ on the edge with
$i - j = 1$, so its sum in $(x_1, 0]$ is at least $4 - K > z$, and
$y_J - y_{J - 1} \ge K - 1$, so $y_J + z \in (y_{J - 1}, y_J]$ while
$z \in (x_1, z]$. Thus suitability holds with independent parity on $z$.

Let $E \neq \emptyset$ be the set of original even-degree non-hub
vertices. Its parity sum $\sum_{v \in E} f(v) \bmod 2$ can achieve both
parities unless $E = \{A_h, B_h\}$ (in which case both $A_h, B_h$ are
internal spine vertices). If $E = \{A_h, B_h\}$, we withhold one
additional leaf at $B_J$:
\begin{itemize}
\item If no leaf was yet withheld and $B_J \notin E$, then
$\deg_T(B_J)$ is odd and at least $3$, so $B_J$ has at least one leaf;
if $B_J \in E$ (possible only for odd $d$), then $A_h B_h$ joins $B_J$
to the next spine vertex, forcing $t = J - 1 \ge 1$.
\item If one leaf was already withheld (even $d$) and none remain, then
originally $t = J - 1 = 1$, so $J = k = 2$ and no leaves lie in the
$B$-class; on this $5$-edge odd spine $A_h B_h = A_1 B_1$, and the last
internal spine vertex in the $A$-class also has original degree $2$,
contradicting $E = \{A_1, B_1\}$.
\end{itemize}
Removing this leaf decreases the $A$-index of the path edge $A_h B_h$
by $1$ while leaving its $B$-index unchanged, breaking $E = \{A_h, B_h\}$
and (for even $d$) keeping $t \le J - 2$ (as $t \ge J$ would make
$A_h B_h$ a pendant edge, impossible).

Choose the offsets and (for even $d$) $z$ to satisfy~\eqref{eq:parity},
then restore the at most two withheld leaves of $B_J$ (parent label
$O(s)$) and all pendant leaves of $z$ (parent label $|z| \le 62$) by
the parity-free extension rule. The total span remains $O(s) = o(n)$,
and gap completion yields an elegant labelling.
\end{proof}

\section{Two hubs with off-path branches}\label{sec:off-path}

\subsection{Generic off-path branch restoration}

\begin{proposition}\label{prop:off-path}
Let $(T_k)$ have even order $n = 2m \to \infty$ and two hubs $A, B$
with $m + o(m)$ leaves each. Let $t$ be a leaf of the skeleton outside
the $A$--$B$ path, with unique skeleton neighbour $v$ and $L \ge 1$
pendant leaves, and set $T' = T - \{t\} - (\text{leaves of } t)$. If
either $\dist_T(A, B) \notin \{2, 4\}$ or $T'$ still contains an
off-path non-leaf, then $T_k$ is elegant for all sufficiently large $k$.
\end{proposition}

\begin{proof}
We first obtain a small integer labelling of $T'$ (possibly of odd
order) assigning distinct integers in $[-R, R]$ ($R = o(m)$) to all
vertices of $T'$ except some original hub leaves, with $A \mapsto 0$,
$B \mapsto 1$ (after reversing if needed), edge sums equal to
$X \setminus \{z\}$ where $X$ is the set of used labels and
$z = \min X$, and both unlabelled hub leaf piles of size $m + o(m)$.
It suffices to work on a subsequence of any infinite sequence of
counterexamples. Pass to one on which the number of non-leaves of
$T'$ either tends to infinity or stays bounded.
\begin{itemize}
\item \emph{Growing number of non-leaves.}
Let $q'_A,q'_B$ be the direct leaf counts of $A,B$ in $T'$.
Since $L=o(m)$, both counts are $m+o(m)$ and
$h'=|V(T')|-q'_A-q'_B=o(m)$. Thus the two hubs form a profile
in~\citep{Buc26} with both limiting proportions $1/2$ and
$h'/q'_A,h'/q'_B\to0$. Use the integer stage before modular completion.
In the archive's \texttt{Core} directory, the two-hub case of
\texttt{ProfileRankSeed.lean}, lines 200--217, assigns $0,1$.
Under the \texttt{SmallHeavy} condition use the ordinary construction
(\texttt{DenseLastCase.lean}, lines 507--521 and 759--770, and
\texttt{BranchSingle.lean}, lines 576--582). The integer table and
its conversion in the latter file (lines 274--286 and 394--467) cover
all vertices outside the piles, omit the least label as a sum, and
bound both the span and the number of drawn hub leaves by $O(h')$.
Otherwise pass to the subsequence supplied by
\texttt{ReservoirEnvelope.lean}, lines 826--845. Its integer construction
(lines 645--733) also omits the least label and has span $O(h')$,
drawing at most $2h'$ leaves at hub $1$ and none at hub $0$.
These arguments work at either parity of $|V(T')|$. Since $0$ is used,
the span controls the radius.
If $v$ happens to be an unlabelled leaf of a hub, swap it with a
labelled leaf of that hub (or attach it at $\max X + 1$ for hub $0$, or
at $z - 1$ for hub $1$, moving $z$ down by $1$).
\item \emph{Bounded non-leaves:} We maintain a connected labelled
subtree with label set $U$, edge-sum set $C$, and a bijection
$\Z \setminus U \to \Z \setminus C$ fixing far-right integers and
shifting far-left integers by $+1$. Start from one of five base seeds
(hubs $0, 1$, shifting all $y < \min U$, and additionally shifting
$y = -1$ in the fourth seed):
\begin{enumerate}
\item $d = 1$: path $(0, 1)$;
\item $d = 6$: path $(0, 2, -1, 4, -4, 3, 1)$;
\item $d = 2$, branch $(-2, 3)$ at path index $1$: path $(0, 2, 1)$;
\item $d = 2$, branch $(-2, 3)$ at path index $2$: path $(0, 2, 1)$;
\item $d = 4$, branch $(3)$ at path index $2$: path $(0, 4, -2, 2, 1)$.
\end{enumerate}
To increase $d$ by $2$, replace the first edge $0, b$ ($0 < b \le R$,
with all exceptional sites in $[-R, R]$) by $0, 4R, b - 4R, b$ and
change vacant integers in $(b - 4R, 2b - 4R)$ from shifted to fixed:
sum $b$ is preserved, $4R$ was fixed and is now used, $b - 4R$ was
shifted, and the new sums $4R, 2b - 4R$ preserve the bijection. This
covers all odd $d$ from~(i), all even $d \ge 6$ from~(ii), and (after
reversing so the guaranteed $2$-edge off-path branch attaches at index
$\ge d/2$) all $d \in \{2, 4\}$ from~(iii)--(v) (prepending $2$
vertices to~(iii)--(iv) yields attachments at indices $3, 4$ for
$d = 4$). Attach all remaining vertices of $T'$ except the
\emph{original} leaves of $A,B$, in parent-first order with non-leaves
first. This includes $v$ even if it has become a hub leaf.
For parent label $s > 0$, pick $x$ far left so $[x, x + s]$
lies in the shifted tail and fix $(x, x + s)$; for $s < 0$, pick $x$
far right so $[x + s, x]$ lies in the fixed tail and shift
$[x + s, x)$; for $s = 0$, take a fresh fixed integer on the right.
Taking the nearest such interval increases the radius by at most
$|s|+2$. Boundedly many non-leaves give bounded parent labels for all
subsequent leaves, so the final radius $R$ is $o(m)$. Fill the unused
integers of $[-R-1,R+1]$ by leaves of hub $0$ on fixed rows and of
hub $1$ on shifted rows. Only the least integer receives its sum
from outside the interval, so it is the sole missing sum. Enlarge
$R$ by one to include the new extremes.
\end{itemize}

Let $a = f(v) \in [-R, R]$, and let $q = m + o(m)$ be the remaining
leaf count at hub $1$. Place all existing labels of $T'$ on the even
coset $2y \in \Z_{2m}$ ($y \in \Z_m$); only the $L$ leaves of $t$ and
some hub leaves will go on the odd coset $2y + 1$. Set
$P_0 = 4R + 11$, let $k \ge 0$ be minimal with $m / 4 + k m \ge L P_0$,
and put $P = \lceil (m / 4 + km) / L\rceil > 4R + 10$. Then
$j := L P \bmod m$ satisfies $j = m / 4 + o(m)$ and
$P \le m / 4 + o(m)$ (if $k > 0$, then $L \to \infty$ and
$P \le P_0 + m/L + 1 = o(m)$).

\begin{itemize}
\item If $a > 0$, assign $t$ even coordinate $-P$, reserve $j$ leaves
of hub $1$ for the odd coset (leaving $b = q - j = 3m/4 + o(m)$ for the
even coset), and put $c = z - b - a$. Place the $b$ even leaves of hub
$1$ on $[c, z) \setminus [-P, -P + a)$ (note $[-P, -P + a) \subset
[c, z)$) and place leaves of hub $0$ on $(-P, -P + a)$. Together with
$t$ (label $-P$, sum $-P + a$), these supply all sums $[c + 1, z]$,
leaving only $c$ missing within an interval of length $3m/4 + o(m)$.
\item If $a \le 0$, assign $t$ even coordinate $P$, reserve $m - j$
leaves of hub $1$ for the odd coset (leaving $b = q - (m - j) =
m/4 + o(m)$ for the even coset), and put $c = z - (b + a)$. Place the
$b$ even leaves of hub $1$ on $[c, z) \cup [P + a, P)$. Together with
$t$ (label $P$, sum $P + a$), $[P + a, P)$ covers sums $[P + a, P]$
(also valid for $a = 0$), and $[c, z)$ again leaves only $c$ missing
within an interval of length at most $m/2 + o(m)$.
\end{itemize}
Fill all remaining free even coordinates with leaves of hub $0$ (both
hub draws are positive and at most $3m/4 + o(m)$). Exactly $m$ leaves
remain for the odd coset ($L$ at $t$ and the rest at hubs $0, 1$), and
the sum of their undoubled parent coordinates in $\Z_m$ is
$-LP + j = 0$ (if $a > 0$) or $LP + (m - j) = 0$ (if $a \le 0$). By
Marshall Hall's theorem~\citep{Hal52}, there is a bijection on $\Z_m$
covering all $m$ odd edge sums. The sole missing sum is the even
residue $2c$, and translating by $-c$ yields an elegant labelling.
\end{proof}

\subsection{Single off-path non-leaf at distances two and four}

\begin{proposition}\label{prop:d2-one}
Let $T$ be formed from the path $(A, D, B)$ with $a, r, b$ pendant
leaves plus one additional non-leaf $F$ carrying $\ell \ge 1$ pendant
leaves and attached to one of $\{A, D, B\}$. If $|V(T)| = 2m \to
\infty$, $a, b = m + o(m)$, and $r + \ell = o(m)$, then $T$ is elegant
for all sufficiently large $m$.
\end{proposition}

\begin{proof}
Reverse the path if needed so $F$ attaches at $A$ ($i = 0$) or $D$
($i = 1$). Assign labels (or even-coset indices) $0, -1, 1$ to
$(A, D, B)$, $Z \ge 3$ to $F$, and $1 - Z$ to one leaf of $F$. Then
$U = \{1 - Z, -1, 0, 1, Z\}$ and $C = \{-1, 0, 1, Z - i\}$. On unused
integers in $[1 - Z, Z]$, fix every integer except that if $i = 1$ we
shift $Z - 1 \mapsto Z$ (at a leaf of $B$); the covered sums are
precisely $[2 - Z, Z]$. Attach the $r$ leaves of $D$ in $r$ disjoint
pairs $(j, j + 1)$ immediately right of $Z$, giving $j$ to a leaf of
$B$ and $j + 1$ to a leaf of $D$ (swapping their two sums). This uses
$r + i$ leaves of $B$; further leaves of $B$ extend left of $1 - Z$ and
further leaves of $A$ extend right, always covering all sums in the
enclosing interval except its least integer.

If $\ell = 1$, perform this directly in $\Z_{2m}$ with $Z \in \{3, 4\}$:
the contribution of $F$ to~\eqref{eq:missing} is $-Z$ while all other
non-leaf labels are unchanged, so one of $Z = 3, 4$ makes the missing
sum even.

If $\ell \ge 2$, put $p = \ell - 1 \ge 1$,
$Z = \lfloor m / (5p)\rfloor$, and $b_E = pZ + b - m = m / 5 + o(m)$.
On the even coset $\Z_m$ (doubled), place the core above, all $r$
leaves of $D$, and $b_E - r - i$ additional leaves of $B$ on the left;
the span is $2Z + 2r + b_E - r - i \le 3m / 5 + o(m) < m$. Fill the
interval to length $m$ with leaves of $A$ on the right (total
$a_E = m - 5 - r - b_E = 4m/5 + o(m)$), omitting one even sum. On the
odd coset $2j + 1$, give the remaining $p$ leaves of $F$ indices
$0, Z, \dots, (p - 1)Z$ (sums $Z, 2Z, \dots, pZ$), give the remaining
$b - b_E = m - pZ$ leaves of $B$ indices $pZ, pZ + 1, \dots, m - 1$
(sums $pZ + 1, \dots, m - 1, 0$), and give all remaining indices to
leaves of $A$ (unchanged). Every odd sum is covered; translating
finishes.
\end{proof}

\begin{proposition}\label{prop:d4-one}
Let $T$ be formed from the path $(A, u, v, w, B)$ with $q_A, p_1, p_2,
p_3, q_B$ leaves plus one additional non-leaf $V$ carrying $k \ge 1$
pendant leaves and attached to any spine vertex. If $|V(T)| = 2m \to
\infty$ and $q_A, q_B = m + o(m)$, then $T$ is elegant for all
sufficiently large $m$.
\end{proposition}

\begin{proof}
Reverse the spine if needed so $V$ attaches at a vertex of label
$D \in \{0, x, y, z\}$ in the cyclic path construction of
\cref{prop:d4-cat} at modulus $M = m$ with $y = \lfloor m/2\rfloor - 1$.
Set $s = m - q_B$, $d_i = p_i + 1$, and
$C \equiv s - d_1 + (d_1 - d_2) y - d_3 z \pmod m$. Assign $V$ a label
$t \in (x, y + z)$:
\begin{itemize}
\item If $D = 0$, take $c' = c \equiv C - kt \pmod m$; the leaf of $A$
labelled $t$ becomes $V$ without changing any sum, leaving $T' = T$
leaves at $B$.
\item If $D \neq 0$, start with original missing sum
$c \equiv t + D \pmod m$ and move the leaf labelled $t$ from $A$ to its
intended parent $D$ to form $V$ (supplying $c$ and leaving $t$ missing).
Put $c' \equiv C - D - kt \pmod m$, arrange $x < c' < t$, and reassign
all leaves in $[c', t)$ from $A$ to $B$ (shifting their sums by $+1$),
leaving $c'$ as the sole missing sum and $T' = T + t - c'$ leaves at
$B$.
\end{itemize}
In both cases, $c' \equiv C - D - kt \pmod m$, so the remaining $m$
leaves have undoubled parent-label sum
$q_B - T' + p_1 x + p_2 y + p_3 z + kt \equiv c' - C + D + kt \equiv 0
\pmod m$.

Choose $z = \operatorname{round}((1/2 - \alpha)m)$ and
$t = \operatorname{round}((1 - \beta)m)$ with $0 < \alpha < \beta < 1/2$
(and $\alpha + \beta < 1/2$ if $D = z$). Then $t \in (x, y + z)$, and
for $D \neq 0$ we have $c / m = 1/2 - \beta + o(1)$ (if $D \in \{x, y\}$)
or $1/2 - \alpha - \beta + o(1)$ (if $D = z$), both strictly inside
$(0, z / m)$. Putting $a_0 = d_3 + \ind_{D = z}$, there exists
$\delta \in \{0, 1/2\}$ (determined by $d_1, d_2, d_3$ and the
attachment) such that $c' / m \equiv \delta + a_0 \alpha + k \beta +
o(1) \pmod 1$. We require
\begin{equation}\label{eq:d4-one-cond}
  \{\delta + a_0 \alpha + k \beta\} \in
  \begin{cases}
    (0,\ 1/2 - \alpha) & \text{if } D = 0, \\
    (1/2,\ 1 - \beta)  & \text{if } D \neq 0.
  \end{cases}
\end{equation}
Put $L = a_0 + k \ge 2$. If $L \ge 20$, varying $\alpha \in [0.05, 0.10]$
and $\beta \in [0.15, 0.20]$ sweeps an interval of length $L / 20 \ge 1$,
hitting fractional part $0.25$ (when $D = 0$) or $0.65$ (when
$D \neq 0$) with uniform margins. If $2 \le L < 20$, first set
$\alpha = \beta = u$: if $\delta$ matches the lower end of the target
interval in~\eqref{eq:d4-one-cond}, take $u > 0$ sufficiently small;
otherwise pick $u$ just above $1 / (2L)$ so $1/2 < Lu < 1 - u$ (when
$D = z$, $L \ge 3$ also ensures $2u < 1/2$). Increasing $\beta$ slightly
preserves all strict inequalities with uniform margins over the finitely
many cases. In every case the initial interval $[c,z)$ still
belongs to hub $1$, and $(1,c)$ to hub $0$, both of length $\Omega(m)$.
Thus $T'$ and $m - T'$ are $\Omega(m)$, and doubling into
the even coset followed by Marshall Hall's theorem~\citep{Hal52} on the
odd coset completes the proof.
\end{proof}

\subsection{Bounded non-leaves with an off-path branch}

We now complete the proof of \cref{thm:two-hubs}(ii) using explicit
suitable integer seeds whose parity vectors span the full affine space
over $\F_2$ on every required coordinate.

\begin{table}[tb]
\hypertarget{gp:tab:seeds}{}%
\centering
\scriptsize
\begin{tabular}{@{}cccl@{}}
\toprule
$d$ & $j$ & $\ell$ & Suitable seed records (internal path labels, then outward branch labels) \\
\midrule
$2$ & $0$ & $2$ & $(-1,3,-2),\ (-2,4,-3),\ (-1,4,-3)$ \\
$2$ & $1$ & $2$ & $(-1,3,-2),\ (2,-2,3),\ (-1,4,-3)$ \\
$2$ & $0$ & $3$ & $(2,-2,3,-3),\ (-1,-2,4,-3),\ (2,-3,4,-4),\ (2,-2,3,-4),\ (3,-3,4,-4)$ \\
$2$ & $1$ & $3$ & $(2,-4,3,-2),\ (-1,-2,5,-4),\ (-1,5,-2,3),\ (2,-2,3,-5),\ (-1,-2,6,-5)$ \\
$3$ & $0$ & $2$ & $(2,-3,3,-2),\ (3,-3,2,-1),\ (2,-4,4,-3),\ (3,-4,4,-3),\ (3,-2,2,-4)$ \\
$3$ & $1$ & $2$ & $(-1,2,3,-3),\ (3,-3,-1,2),\ (-2,2,4,-3),\ (2,-2,-1,4),\ (-3,2,5,-4)$ \\
$4$ & $0$ & $2$ & $(-3,4,-1,2,-4),\ (2,-2,3,-1,4),\ (2,-1,-2,4,-4),\ (-4,5,-2,2,-5),$ \\
    &     &     & $(-4,5,-1,2,-5),\ (-4,5,-1,3,-5)$ \\
$4$ & $1$ & $2$ & $(-1,-2,3,4,-4),\ (2,-3,3,-1,4),\ (4,-4,2,-2,3),\ (-3,3,2,5,-4),$ \\
    &     &     & $(-1,5,-5,3,-2),\ (-1,5,-3,2,-2)$ \\
$4$ & $2$ & $2$ & $(-2,4,-1,-3,2),\ (-1,-2,3,4,-4),\ (2,-3,3,4,-1),\ (2,-1,-2,4,-4),$ \\
    &     &     & $(4,-3,2,3,-1),\ (-3,5,-2,-4,2)$ \\
$5$ & --- & $0$ & $(3,-1,2,-2),\ (2,-3,4,-1),\ (2,-1,4,-4),\ (4,-2,3,-4),\ (2,-1,5,-5)$ \\
$6$ & --- & $0$ & $(2,3,-2,5,-5),\ (3,2,-3,5,-4),\ (5,-4,4,-1,-2),\ (2,3,-3,6,-5),$ \\
    &     &     & $(2,3,-2,5,-6),\ (2,4,-3,6,-6)$ \\
\bottomrule
\end{tabular}
\caption{\raggedright Explicit suitable integer seeds with hub labels $0$ and $1$
for \cref{thm:two-hubs}(ii). Key $(d, j, \ell)$ denotes a hub path of
length $d$ with an $\ell$-edge branch attached at zero-based path index
$j$. For $(2, 0, 2)$ and $(2, 1, 2)$, the parity vectors have full
affine span over $\F_2$ on the first two coordinates; in every other
family they have full affine span on all coordinates.}
\label{tab:seeds}
\end{table}
\ifnum\value{table}=2\relax\else
  \PackageError{graph-puzzles}{Check references to tab:seeds}{}\fi

\begin{proof}[Proof of \cref{thm:two-hubs}(ii)]
Direct addition verifies that each of the $55$ records in
Table~\hyperlink{gp:tab:seeds}{2} has distinct vertex labels and satisfies
$u_i < c_i \le u_{i + 1}$ for its sorted edge sums $c_i$.
In each family, discard untested coordinates, subtract its first row
from the others and reduce modulo two. The ranks in table order are
$2,2,4,4,4,4,5,5,5,4,5$, the full dimensions. Thus each family attains
both sum parities on every nonempty subset of its tested coordinates.

We extract a suitable seed of bounded size inside $T_k$ whose parity
vectors on all non-leaf seed vertices other than the hubs have full
affine span over $\F_2$:
\begin{itemize}
\item For $d = 1$, the hub edge $(0, 1)$ itself is suitable (with no
internal coordinates).
\item For $2 \le d \le 4$, since some non-leaf lies off the hub path,
there exists a $2$-edge branch going off the hub path; reverse the hubs
if needed so its attachment index satisfies $j \le d / 2$. When $d = 2$
and the end-vertex of this $2$-edge branch is a non-leaf, extend the
branch by one further edge (a leaf or non-leaf child), using family
$(2, j, 3)$ instead of $(2, j, 2)$. Thus whenever a coordinate is
untested (the third coordinate of $(2, j, 2)$), that vertex has degree
$1$ in $T_k$.
\item For $d \ge 5$, we proceed by induction in steps of $2$ using
path-only suitable seeds whose first internal label $a$ is positive and
last internal label is negative (verified in Table~\hyperlink{gp:tab:seeds}{2} for
$d = 5, 6$). Given such a seed of length $d - 2$, replace its first
edge $(0, a)$ by $(0, X, a - X, a)$ for a sufficiently large positive
integer $X$: the sum $a$ is retained, the new sums are $X$ and
$2a - X$, the new extremes are $a - X$ and $X$, and
$a - X < 2a - X \le \min u_i$. Suitability and the sign conditions
persist. Varying the parity of $X$ and projecting onto the old
coordinates (which have full affine span by induction) spans the full
hyperplane defined by the single relation that the \emph{first three}
internal parities sum to $0$. Reversing the path and applying
$x \mapsto 1 - x$ preserves suitability (edge sums transform by
$c \mapsto 2 - c$) and preserves the end-vertex sign conditions.
Indeed $u<c\le v$ implies $1-v<2-c\le 1-u$ for integers.
Each parity is complemented, so the second family spans the distinct
hyperplane where the \emph{last three} internal parities sum to $1$. Together, the two
families have full affine span over $\F_2$ on all $d - 1$ internal
coordinates.
\end{itemize}

Starting from the chosen seed, attach all remaining non-leaves of $T_k$
in connected order via the parity-free extension rule. Because the
number of non-leaves is bounded, all non-leaf labels remain bounded.
Let $E \neq \emptyset$ be the set of original even-degree non-hub
vertices. If $E$ contains any vertex outside the seed, prescribe its
parity at insertion to satisfy~\eqref{eq:parity}; otherwise $E$ is a
nonempty subset of the tested seed coordinates, so some seed in the
family satisfies~\eqref{eq:parity}. Finally, attach all remaining
non-hub leaves via the parity-free extension rule. Each leaf attaches
to an already-labelled non-leaf of bounded label, so each leaf increases
the span by $O(1)$, keeping the total span $O(s) = o(n)$. Gap
completion now yields an elegant labelling of $T_k$.
\end{proof}

\begingroup
\setlength{\bibsep}{0pt}
\Needspace{22\baselineskip}
% Keep reference text explicit for source-based bibliography extractors.

\endgroup

\end{document}